\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{5d01e73600e04f6846816ce836e13b915c3d85587cc298a80428040b94cce20f}
\newcommand{\revB}{b2ca906e91ec0ce57c05c537f53567877ed8de1d52ec21ba8a026a0afba2638f}
\newcommand{\revP}{main}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\Zm}[1]{\mathbb Z/#1}
\newcommand{\nset}[1]{[#1]}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}

\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ind}[1]{\mathbf 1[#1]}
\DeclareMathOperator{\val}{val}
\renewcommand{\Re}{\operatorname{Re}}

\newcommand{\Cj}{\mathcal C}
\newcommand{\cube}[1]{\Omega_{#1}}
\newcommand{\wt}[1]{w(#1)}
\newcommand{\cs}[2]{t_{#1}(#2)}
\newcommand{\cp}[3]{T_{#1}(#2,#3)}
\newcommand{\gi}[2]{I_{#1}(#2)}
\newcommand{\ga}[2]{J_{#1}(#2)}
\newcommand{\unorm}[2]{\lVert #1\rVert_{U^{#2}}}
\newcommand{\md}[1]{\Delta_{#1}}
\newcommand{\ee}[1]{e(#1)}
\newcommand{\nlog}[1]{\ell(#1)}
\newcommand{\Kx}[1]{K(#1)}
\newcommand{\dm}[1]{d_{#1}}
\newcommand{\km}[1]{k_{#1}}
\newcommand{\Lst}{L_{\ast}}
\newcommand{\Mst}{M_{\ast}}
\newcommand{\mf}{\mathbf m}

\newcommand{\dualf}[2]{\mathcal D_{#1}#2}
\newcommand{\fc}[1]{\widehat{#1}}
\newcommand{\dualg}[1]{\widehat{#1}}
\newcommand{\energy}[1]{E(#1)}
\newcommand{\rep}[2]{r_{#1}(#2)}
\newcommand{\nb}[1]{S_{#1}}
\newcommand{\codeg}[2]{d(#1,#2)}
\newcommand{\gE}[2]{E_{#1}(#2)}
\newcommand{\vd}[3]{V^{#1}_{#2,#3}}
\newcommand{\hd}[3]{H^{#1}_{#2,#3}}
\newcommand{\boxc}[3]{R_{#1}(#2,#3)}
\newcommand{\boxa}[1]{Z(#1)}
\newcommand{\boxm}[1]{\rho(#1)}
\newcommand{\fw}[3]{W_{#1}(#2,#3)}
\newcommand{\pw}[2]{p_{#1}(#2)}
\newcommand{\bd}[2]{B_{#1}(#2)}
\newcommand{\tp}[2]{#1^{\otimes #2}}
\newcommand{\htail}[1]{\sigma_{#1}}

\title{Product correlations and polynomial inverse transfer for Gowers norms on groups of coprime torsion}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Product correlations and inverse transfer for coprime torsion}

\hypersetup{
  pdftitle={Product correlations and polynomial inverse transfer for Gowers norms on groups of coprime torsion},
  pdfauthor={Yifeng Li},
  hypertexnames=false,
  pdfsubject={Let s >= 2, let m be a positive integer, and let A and B be finite abelian groups with mA = 0 such that multiplication by m is injective on B. Every function f on A x B of modulus at most one with U\textasciicircum s norm at least delta > 0 satisfies |E f(a,b)u(a)v(b)| >= delta\textasciicircum(2\textasciicircum s K(m)\textasciicircum(s-2)) for some functions u on A and v on B of modulus at most one, where K(m) = min(40m+45, 240(1+floor(log2 m))). The bound does not depend on B. A function on Z/m x Z/(m+1) shows that exponents of order log m are necessary at order three, where the bound above has this order. A bound of the same kind holds for any number of factors of pairwise coprime torsion, which answers a question of Candela, Gonzalez-Sanchez and Szegedy by an elementary argument. Finally, for factors of pairwise coprime torsion, polynomial inverse theorems with power bounds and polynomials of degree at most s-1 with values in the circle on the factors imply one of the same kind on their product, in which the phase is a sum of polynomials on the factors. All bounds are explicit. The results are formalised in Lean 4.},
  pdfkeywords={Gowers norms, inverse theorems, bounded torsion, product correlation, non-classical polynomials, additive combinatorics, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $s\ge2$, let $m$ be a positive integer, and let $A$ and $B$ be finite abelian groups with
$mA=0$ such that multiplication by $m$ is injective on $B$. We prove that every function
$f\colon A\times B\to\C$ of modulus at most one with $\unorm fs\ge\delta>0$ satisfies
$\abs{\E_{(a,b)}f(a,b)u(a)v(b)}\ge\delta^{2^s\Kx m^{s-2}}$ for some functions $u$ on $A$ and $v$
on $B$ of modulus at most one, where $\Kx m=\min(40m+45,240(1+\fl{\log_2m}))$. The bound does not
depend on $B$. A function on $\Zm m\times\Zm{(m+1)}$ shows that exponents of order $\log m$ are
necessary at order three, where the bound above has this order. We prove a bound of the same kind for any number of factors
of pairwise coprime torsion, which answers a question of Candela, Gonz\'alez-S\'anchez and Szegedy
by an elementary argument. Finally, for factors of pairwise coprime torsion, polynomial inverse
theorems with power bounds and polynomials of degree at most $s-1$ with values in the circle on the
factors imply one of the same kind on their product, in which the phase is a sum of polynomials on
the factors. All bounds are explicit. The results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

Let $G$ be a finite abelian group and $s\ge1$. The $U^s$ norm of a function $f\colon G\to\C$
(\cref{def:norm}) is the $2^s$-th root of the modulus of the average, over all $s$-dimensional
parallelepipeds of $G$, of the product of the values of $f$ at the vertices, with a conjugation at
every vertex of odd weight. An inverse theorem for the $U^s$ norm on a class of groups asserts that
every bounded $f$ with $\unorm fs\ge\delta$ correlates with a function of a prescribed algebraic
kind, with a lower bound for the correlation that depends only on $\delta$, $s$ and the class. This
paper is about two such statements on products of finite abelian groups of coprime torsion:
correlation with products of functions of the single factors, and correlation with phases of sums
of polynomials on the individual factors.

For groups of bounded torsion, Candela, Gonz\'alez-S\'anchez and Szegedy prove the following by
nilspace theory. Their Corollary~1.8 \cite[p.~4]{CGSBounded} states that for $k\in\N$ and pairwise
coprime $m_1,\dots,m_n$, with $n\ge2$ as their Definition~1.7 requires, every bounded $f$ on a
product of finite abelian groups $Z_i$ of torsion $m_i$ with $\unorm f{k+1}>\delta$ has $(n,1)$-cut
norm above some $\epsilon(\delta,m_1,\dots,m_n,k)>0$, that is,
$\abs{\E_xf(x)\prod_iu_i(x_i)}>\epsilon$ for some functions $u_i$ on $Z_i$ with values in the
closed unit disc. In the paragraph after that corollary they observe that the coprimality condition
cannot be dropped: on $\mathbb F_2^\ell\times\mathbb F_2^\ell$ the function
$(x,y)\mapsto(-1)^{\sum_ix_iy_i}$ has $U^3$ norm $1$ and four-cycle norm $2^{-\ell/4}$. In
Question~6.3 \cite[p.~26]{CGSBounded} they ask whether there is an elementary proof of their
Corollary~1.8. At order two the classical Fourier argument gives the following estimate, recorded
for example in \cite[Proposition~2.2 with (2.5), p.~9]{GreenTaoU3}: on every finite abelian group,
$\sup_\xi\abs{\fc f(\xi)}\ge\unorm f2^2$ for every $f$ with values in the unit disc.

We prove power bounds of this kind with explicit exponents by an elementary argument. In the
two-factor case the exponent depends only on $s$ and on an annihilator of the first factor
(\cref{thm:two-factor}). A cyclic example with consecutive moduli shows that for $s\ge3$ some dependence on
the torsion is necessary and that at order three the dependence of \cref{thm:two-factor} on the
annihilator has the correct logarithmic order (\cref{thm:consecutive} and the second paragraph after it).
The two-factor bound extends to any number of factors of pairwise coprime torsion
(\cref{thm:many-factor}), and polynomial inverse theorems with power bounds on the factors give one
on their product (\cref{thm:inverse}).

Throughout, ``bounded'' means complex valued with modulus at most one, the groups of the statements
are finite abelian groups, $\N$ contains $0$, $\nset n=\{0,\dots,n-1\}$, $\T=\R/\Z$ and
$\ee t=\exp(2\pi i\tilde t)$ for any representative $\tilde t\in\R$ of $t\in\T$
(\cref{sec:conventions}). The exponents are built from the following numbers
(\cref{def:exponents}, \eqref{eq:K} and \eqref{eq:LM}). For $s,m\in\N$ let $q=2^s$, let
$\nlog m=\fl{\log_2m}$ for $m\ge1$ and $\nlog0=0$, and put
\[
\dm m=\min(m+1,\,3+6\nlog m),\qquad\km m=40\dm m+5,\qquad
\Kx m=\min\bigl(40m+45,\,240(1+\nlog m)\bigr),
\]
so that $\km m\le\Kx m$ (\cref{lem:exponents}). For a family $\mf=(m_i)_{i\in\nset n}$ of natural
numbers and real numbers $D_i$, $i\in\nset n$, put
\[
\Lst=\prod_{i\in\nset n}2^{s+1}\km{m_i}^{s-2},\quad L=\prod_{i\in\nset n}2^{s+1}\Kx{m_i}^{s-2},\quad
\Mst=\Lst\prod_{i\in\nset n}2D_i,\quad M=L\prod_{i\in\nset n}2D_i,
\]
each product containing the entire displayed factor indexed by $i$.

\subsection{Main results}

\begin{theorem}\label{thm:two-factor}
Let $s,m\in\N$ with $s\ge2$, and let $A$ and $B$ be finite abelian groups such that $mA=0$ and
$b\mapsto mb$ is injective on $B$. Let $f\colon A\times B\to\C$ be bounded and let $\delta$ be a
real number with $0<\delta\le\unorm fs$. Then there are bounded functions $u\colon A\to\C$ and
$v\colon B\to\C$ with
\[
\delta^{q\km m^{s-2}}\le\Bigl\lvert\E_{z\in A\times B}f(z)u(z_1)v(z_2)\Bigr\rvert .
\]
If $m\ge1$, there are also bounded $u$ and $v$ with
$\delta^{q\Kx m^{s-2}}\le\abs{\E_zf(z)u(z_1)v(z_2)}$.
\end{theorem}

The hypotheses on $B$ concern only the multiplication by $m$; the order and the exponent of $B$ do
not enter the bound.

The next theorem concerns one function on the product of two cyclic groups of consecutive orders.
For every $m\ge1$ these groups satisfy the hypotheses of \cref{thm:two-factor}: $m$ annihilates
$\Zm m$, and multiplication by $m$ is injective on $\Zm{(m+1)}$.

\begin{theorem}\label{thm:consecutive}
Let $m\ge1$ and let $f\colon\Zm m\times\Zm{(m+1)}\to\C$ be a function with
\[
f(a,b)=\exp\bigl(2\pi i\,\val(a)\val(b)/m\bigr)\qquad\text{for all }(a,b)\in\Zm m\times\Zm{(m+1)},
\]
where $\val(a)\val(b)$ is the product of the two natural numbers. Then:
\begin{enumerate}[label=(\alph*)]
\item $\abs{f(z)}=1$ for every $z$;
\item every pair of bounded functions $u\colon\Zm m\to\C$ and $v\colon\Zm{(m+1)}\to\C$ satisfies
\[
\Bigl\lvert\E_{z\in\Zm m\times\Zm{(m+1)}}f(z)u(z_1)v(z_2)\Bigr\rvert\le\frac{\sqrt{m+3}}{m+1}
\le\sqrt{2/(m+1)};
\]
\item $\unorm fs\ge1/2$ for every $s\in\N$ with $s\ge3$;
\item if $s\in\N$ with $s\ge3$ and $C$ is a real number such that for every bounded
$g\colon\Zm m\times\Zm{(m+1)}\to\C$ with $\unorm gs\ge1/2$ there are bounded functions
$u\colon\Zm m\to\C$ and $v\colon\Zm{(m+1)}\to\C$ with $(1/2)^C\le\abs{\E_zg(z)u(z_1)v(z_2)}$, then
$\tfrac12\log_2\bigl((m+1)/2\bigr)\le C$ and $\log_2\bigl((m+1)/\sqrt{m+3}\bigr)\le C$.
\end{enumerate}
\end{theorem}

Phases of a product of digits are used for the same purpose in
\cite[Example~2.4, p.~10]{GreenTaoU3}, a function on $\Zm N$ with $U^3$ norm bounded below and
correlation $O(N^{-c})$ with every quadratic phase, and in
\cite[Proposition~23, p.~31]{SchwarzmaierFive}, which states that the exponent $C_{p,s}$ of an
inverse bound $c_{p,s}\delta^{C_{p,s}}$ for $U^{s+1}$ on $\mathbb F_p^n$ satisfies
$C_{p,s}\gg_s\log p$ as $p\to\infty$. \Cref{thm:consecutive} is an obstruction of this kind for
product correlations, on the consecutive coprime cyclic groups $\Zm m\times\Zm{(m+1)}$.

For $s,m\in\N$ we call a real number $C$ admissible for $(s,m)$ if for all finite abelian
groups $A$ and $B$ with $mA=0$ such that $b\mapsto mb$ is injective on $B$, every bounded
$f\colon A\times B\to\C$ and every real number $\delta$ with $0<\delta\le\unorm fs$ there are
bounded $u\colon A\to\C$ and $v\colon B\to\C$ with $\delta^C\le\abs{\E_zf(z)u(z_1)v(z_2)}$. By
\cref{thm:two-factor}, if $s\ge2$ and $m\ge2$, the number $2^s(480\log_2m)^{s-2}$ is admissible for
$(s,m)$, and some real number $C\le2120\log_2m$ is admissible for $(3,m)$. By
\cref{thm:consecutive}(d), if $s\ge3$, $m\ge1$ and $C$ is admissible for $(s,m)$, then
$\log_2\bigl((m+1)/\sqrt{m+3}\bigr)\le C$, and $\frac12\log_2(3/2)\log_2m\le C$ if moreover $m\ge2$.
These bounds are proved in \cref{sec:obstruction}. At order three, exponents of order
$\log m$ are therefore necessary and sufficient. For $s\ge4$, \cref{sec:open} asks for the order of
growth.

\begin{theorem}\label{thm:many-factor}
Let $n,s\in\N$ with $s\ge2$, let $\mf=(m_i)_{i\in\nset n}$ be a pairwise coprime family of natural
numbers, and let $(A_i)_{i\in\nset n}$ be a family of finite abelian groups with $m_iA_i=0$ for
every $i$. Let $f\colon\prod_{i\in\nset n}A_i\to\C$ be bounded and let $\delta$ be a real number
with $0<\delta\le\unorm fs$. Then there are bounded functions $u_i\colon A_i\to\C$, $i\in\nset n$,
with
\[
\delta^{q\Lst^{q-1}}\le\Bigl\lvert\E_xf(x)\prod_{i\in\nset n}u_i(x_i)\Bigr\rvert .
\]
If $n\ge2$ and $m_i\ge1$ for every $i$, there are also bounded $u_i$ with
$\delta^{qL^{q-1}}\le\abs{\E_xf(x)\prod_iu_i(x_i)}$.
\end{theorem}

With $s=k+1$, \cref{thm:many-factor} answers Question~6.3 of \cite[p.~26]{CGSBounded}
affirmatively for $k\ge1$, with explicit power bounds in place of the unspecified $\epsilon$ of
their Corollary~1.8.

The last main theorem replaces the product tests by polynomial phases (\cref{def:polynomial}). Its
hypothesis is an inverse theorem with a power bound on every factor; all of it is fixed before the
function on the product is chosen.

\begin{theorem}\label{thm:inverse}
Let $n,s\in\N$ with $s\ge2$, let $\mf=(m_i)_{i\in\nset n}$ be a pairwise coprime family of natural
numbers, and let $(A_i)_{i\in\nset n}$ be a family of finite abelian groups with $m_iA_i=0$ for
every $i$; put $X=\prod_{i\in\nset n}A_i$. Let $c$ and $D_i$, $i\in\nset n$, be real numbers with
$0<c\le1$ and $D_i\ge1$, and assume that for every $i\in\nset n$, every bounded $g\colon A_i\to\C$
and every real number $\eta$ with $0<\eta\le\unorm gs$ there is a polynomial $P\colon A_i\to\T$ of
degree at most $s-1$ with
\[
c\eta^{D_i}\le\Bigl\lvert\E_{a\in A_i}g(a)\ee{-P(a)}\Bigr\rvert .
\]
Then for every bounded $f\colon X\to\C$ and every real number $\delta$ with $0<\delta\le\unorm fs$
there are polynomials $Q_i\colon A_i\to\T$ of degree at most $s-1$, $i\in\nset n$, such that
$x\mapsto\sum_{i\in\nset n}Q_i(x_i)$ is a polynomial of degree at most $s-1$ on $X$ and
\[
\bigl(c\delta^q\bigr)^{(\Mst+1)^{q-1}}\le c\,\Bigl\lvert\E_{x\in X}f(x)\,
\ee{-\textstyle\sum_{i\in\nset n}Q_i(x_i)}\Bigr\rvert .
\]
If $m_i\ge1$ for every $i$, there are also such polynomials $Q_i$ with
$\bigl(c\delta^q\bigr)^{(M+1)^{q-1}}\le\abs{\E_{x\in X}f(x)\ee{-\sum_iQ_i(x_i)}}$. The outer
exponents are the real numbers $(\Mst+1)^{q-1}$ and $(M+1)^{q-1}$. If $m_i\ge1$ for every $i$ and
the hypothesis holds with $c_i\eta^{D_i}$ in place of $c\eta^{D_i}$ for real numbers $c_i>0$,
$i\in\nset n$, then this last conclusion holds with $c=\min(\{1\}\cup\{c_i:i\in\nset n\})$.
\end{theorem}

Applied to the primary components, \cref{thm:inverse} gives a transfer to every finite abelian group
$G$ with $aG=0$ for a squarefree positive integer $a$ (\cref{cor:squarefree} in
\cref{sec:inverse}).

\subsection{Comparison with earlier work}

\Cref{thm:two-factor} gives, for two factors, an elementary proof of a power form of
\cite[Corollary~1.8]{CGSBounded}.
There the lower bound $\epsilon(\delta,m_1,m_2,k)$ is unspecified
and depends on the torsions of both factors; here it is $\delta^{q\km m^{s-2}}$, and of the second
factor only the injectivity of multiplication by $m$ is used. At order two, \eqref{eq:order-two}
gives a correlation $\delta^2$ with a character (\cref{sec:cubes-fourier}), as in the estimate
recalled above. For $s\ge3$, \cref{thm:two-factor} adds to the qualitative statement the
power dependence on $\delta$ and the uniformity in the second factor.

\Cref{thm:consecutive} concerns factors of coprime orders $m$ and $m+1$, in contrast to the example
on $\mathbb F_2^\ell\times\mathbb F_2^\ell$ after \cite[Corollary~1.8]{CGSBounded}, whose two
factors are equal. By its parts (b) and (c), the correlations of its function with products are at
most $\sqrt{m+3}/(m+1)$, which tends to zero as $m\to\infty$, while its $U^s$ norms for $s\ge3$ stay at
least $1/2$. In \cite[Remark~3.19, p.~15]{CGSBounded} the authors state that, for ultraproducts $A$ and
$B$ of sequences of finite abelian groups with uniformly bounded torsions and coprime orders, the
$k$-th Fourier $\sigma$-algebra of $A\times B$ is the product of those of $A$ and $B$, and that both
assumptions are necessary; the remark contains no example and no bound. \Cref{thm:two-factor} needs
bounded torsion on the first factor only. \Cref{thm:consecutive} lets both torsions grow.

For a squarefree positive integer $m=p_1\cdots p_r$ with distinct primes $p_i$, a finite abelian group $Z$ with $mZ=0$ and $p_i$-primary components $Z_i$, $k\in\N$ and $\delta>0$, Candela, Gonz\'alez-S\'anchez and Szegedy
\cite[Corollary~3.17, p.~14]{CGSBounded} prove that there is $\epsilon(\delta,k,m)>0$ such that every bounded $f$ on $Z$ with $\unorm f{k+1}>\delta$ satisfies
$\abs{\E_xf(x)\ee{\phi_1(x_1)+\dots+\phi_r(x_r)}}>\epsilon$ for some polynomials $\phi_i\colon Z_i\to\T$ of degree at most $k$, where $x_i$ is the component of $x$ in $Z_i$.
Jamneshan, Shalom and Tao \cite[Theorem~1.11, p.~9]{JamneshanShalomTao} state that for integers $m\ge1$ and $k\ge1$ and
$\delta>0$ there is $\epsilon(k,m,\delta)>0$ such that every bounded $f$ on a finite abelian
group of exponent $m$ with $\unorm f{k+1}>\delta$ satisfies $\abs{\E_xf(x)\ee{-P(x)}}>\epsilon$ for
some polynomial $P$ of degree at most $k$; the theorem does not specify $\epsilon$.
\Cref{thm:inverse} is an implication between quantitative statements: a power bound on every factor
gives a power bound on the product, with an explicit exponent and with a sum of polynomials of the
factors. On such a product every polynomial is determined by its restrictions to the factors
(\cref{lem:split}).

Inverse theorems with power bounds on $\mathbb F_p^n$ are stated in the following works. At order
three, Gowers, Green, Manners and Tao \cite[Corollary~1.6]{GGMTMarton} give a correlation $\gg K^{-C}$ with a quadratic phase on
$\mathbb F_2^n$ when $\unorm f3\ge1/K$, and \cite[Corollary~1.2]{GGMTTorsion} a correlation
$\gg\eta^{O(p^3)}$ on $\mathbb F_p^n$ for odd $p$ when $\unorm f3\ge\eta$, $0<\eta\le1/2$. Green and
Peluse \cite[Theorem~1.1, p.~2]{GreenPeluseU4} prove that for a fixed prime $p$, $0<\delta<1/2$ and
bounded $f$ on $\mathbb F_p^n$ with $\unorm f4\ge\delta$ some polynomial $P\colon\mathbb F_p^n\to\T$
of degree at most three satisfies $\abs{\E_xf(x)\ee{P(x)}}\gg_p\delta^{O_p(1)}$. The note
\cite{ClaudeGowersFour} states, for every prime $p$, all $n$ and $0<\delta\le1/2$, a correlation
$\delta^{C(p)}$ with a phase of degree at most three when $\unorm f4\ge\delta$ (Theorem~1.1(a,b),
pp.~1--2). Schwarzmaier \cite[Theorem~1, p.~1]{SchwarzmaierFive} states, for every prime $p$ and
every $\delta>0$, a correlation $\delta^{C_p}$ with a polynomial of degree at most four when
$\unorm f5\ge\delta$. For higher orders, \cite[Theorem~1.1, p.~2]{HexagonHighChar} states a
correlation $c_{p,s}\delta^{C_{p,s}}$ with a classical polynomial of degree at most $s-1$ for
$s\ge3$, primes $p>s-1$ and $0<\delta\le1$.

The large fibre of \cref{prop:fibre} rests on a covering of the dilates $j\cdot P$ of a set $P$ by
translates of $P-P$, at a cost that grows with the number of binary digits of $j$
(\cref{lem:cover}); bounds with an exponent logarithmic in the sizes of the dilates for sums of
dilates were proved by Bukh \cite[Theorem~3, p.~2]{Bukh}, who shows that $\card{A+A}\le K\card A$ or
$\card{A-A}\le K\card A$ implies
$\card{\lambda_1\cdot A+\dots+\lambda_k\cdot A}\le K^{7+12\sum_i\log_2(1+\abs{\lambda_i})}\card A$.

\subsection{Outline of the proofs}

After the conventions and cube identities of \cref{sec:defs}, the proof of \cref{thm:two-factor} occupies \cref{sec:energy,sec:twofactor}. The rectangle
coefficients $\boxc gat$ of a function $g$ on $A\times B$ have a mean $\boxa g$ that bounds a
product correlation of a bounded $g$ from below (\cref{lem:box}). Restricting two cube directions
gives $\Re\ga sg\le\Re\bd{s-2}g$, where $\bd0g=\boxa g$ and $\bd1g=\boxm g$ is the mean square of the
rectangle coefficients (\cref{prop:descent}). The Fourier weights of the horizontal derivatives on
$B$ admit a second expression in terms of the Fourier coefficients of the vertical derivatives on
$A$ (\cref{lem:box}). This identity converts concentration of the weights into additive energy of a
frequency graph (\cref{lem:fourth-moment}). A quantitative Balog--Szemer\'edi--Gowers argument for
graphs (\cref{prop:bsg}) gives a dense part of this graph with a small difference set; on it the
first projection is injective, while multiplication by $m$ annihilates $A$ and is injective on
$\dualg B$, and the covering of dilates of \cref{lem:cover} bounds the number of frequencies
(\cref{prop:fibre}). One common frequency then contributes to the mean (\cref{lem:concentration}),
and the tensor-power argument of \cref{sec:twofactor-power} removes the remaining constant, which
gives $\boxm g^{\km m}\le\Re\boxa g$ for bounded $g$. The descent of \cref{prop:descent} applies
this bound $s-2$ times (\cref{lem:cut}).

\Cref{sec:obstruction} proves \cref{thm:consecutive}: the upper bound comes from a Fourier expansion
in the first coordinate, Parseval on $\Zm m$ (\cref{lem:columns}) and the Cauchy--Schwarz inequality with the weights $2,1,\dots,1$, and the lower bound for the third
norm from the fact that a two-dimensional cube product of the function is a constant phase when no
carry occurs in the second coordinate (\cref{lem:third-norm}). \Cref{sec:manyfactor} proves
\cref{thm:many-factor}: pairwise coprimality makes multiplication by the first annihilator injective
on the product of the other factors, so that \cref{lem:cut} separates one coordinate at a time for
every bounded function satisfying the dual bound \eqref{eq:dual} (\cref{lem:product-tests}), and the
proof of \cref{thm:many-factor} replaces the vertices of a Gowers inner product one at a time by
products of functions of the coordinates. \Cref{sec:inverse} proves \cref{thm:inverse}: the
coordinate tests are replaced by polynomial phases with the factor hypotheses (\cref{lem:phase}),
and in the proof of \cref{thm:inverse} the losses obey the recurrence \eqref{eq:loss} and the phases
at all vertices collapse to one phase on the product. \Cref{sec:open} lists open questions.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batches \href{https://github.com/clareLab/math/tree/\rev/batches/B0056}{\texttt{B0056}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) and
\href{https://github.com/clareLab/math/tree/\revB/batches/B0069}{\texttt{B0069}} (commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where \cref{thm:two-factor,thm:many-factor}
contain the results \texttt{R0118} and \texttt{R0119} of \texttt{B0056}, \cref{thm:consecutive}
contains the results \texttt{R0147} and \texttt{R0148} of \texttt{B0069}, and \cref{thm:inverse}
contains the result \texttt{R0146} of \texttt{B0069}; and in the Lake projects
\href{https://github.com/yifen9/math/tree/\revP/papers/P0026/lean}{\texttt{papers/P0026/lean}} and
\href{https://github.com/yifen9/math/tree/\revP/papers/P0026/lean-inverse}{\texttt{papers/P0026/lean-inverse}}
of \cite{li2026math}, which restate the
five results and prove the statements that the batches do not contain. \Cref{app:lean} lists the
declarations of every numbered statement.

\section{Conventions and cube identities}\label{sec:defs}\label{sec:cubes}

This section fixes the conventions of the paper and proves the identities for cube products, Gowers
norms and Fourier coefficients on which the later sections rely.

\subsection{Conventions}\label{sec:conventions}

The set $\N$ contains $0$, and $\nset n=\{0,1,\dots,n-1\}$. For natural numbers $a$ and $b$ we write
$a\tm b=\max(a-b,0)$; wherever a difference of natural numbers occurs as an exponent, a degree or an
index, it is this truncated difference. An empty product is $1$ and an empty sum is $0$. For $m\ge1$,
$\fl{\log_2m}$ is the largest $k\in\N$ with $2^k\le m$; we put $\nlog m=\fl{\log_2m}$ for $m\ge1$ and
$\nlog0=0$. For real $x>0$ and $y$ the power $x^y$ is $\exp(y\log x)$, and $\log_2x=\log x/\log2$. We
use $0^\alpha=0$ for real $\alpha>0$ and $x^0=1$, including $0^0=1$, for natural powers. For $m\ge1$
and $a\in\Zm m$, $\val(a)\in\{0,\dots,m-1\}$ is the least nonnegative integer representing $a$.

Abelian groups are written additively. For a family $(A_i)_{i\in\nset n}$ of groups,
$\prod_{i\in\nset n}A_i$ is the group of tuples $x=(x_i)_{i\in\nset n}$ with $x_i\in A_i$ under
coordinatewise addition; for $n=0$ it has exactly one element. A family $(m_i)_{i\in\nset n}$ of
natural numbers is pairwise coprime if $\gcd(m_i,m_j)=1$ whenever $i\ne j$. For $m\in\N$ and an
element $a$ of an abelian group $A$, $ma$ is the $m$-fold sum of $a$, and $mA=0$ means that $ma=0$ for
every $a\in A$; the integer $m$ need not be the exponent of $A$.

For a finite set $X$ and a function $\phi$ on $X$ we write
$\E_{x\in X}\phi(x)=\card X^{-1}\sum_{x\in X}\phi(x)$, which is $0$ if $X$ is empty; $\phi$ takes
values in $\C$ or $\R$, or, in the identities of Fubini type and of translation invariance below, in
any additive commutative monoid that is a module over the nonnegative rationals. We write
$\E_{x\in X,\,y\in Y}$ for $\E_{x\in X}\E_{y\in Y}$ and omit the domain when it is clear, as in
$\E_xf(x)$ for the average over a finite group. A complex-valued function is bounded if its values
have modulus at most one. We use without reference that conjugation commutes with averages; that, by
Fubini, an average over $X\times Y$ or over $G^{r+1}=G\times G^r$ is the iterated average,
that two iterated averages may be interchanged and the order of three may be reversed; that $\E_x\phi(x+a)=\E_x\phi(x-a)=\E_x\phi(x)$ on a finite
abelian group, by translation invariance; that on a nonempty set some term of a complex average has
modulus at least that of the average; that $(\E_i\phi(i))^j\le\E_i\phi(i)^j$ for $\phi\ge0$ on a
nonempty set and $j\in\N$, by the power-mean inequality; that $(\E_i\phi(i))^2\le\E_i\phi(i)^2$ for
real $\phi$ and $\abs{\E_i\phi(i)}^2\le\E_i\abs{\phi(i)}^2$ for complex $\phi$, by Cauchy--Schwarz;
and that $\abs{\E_i\phi(i)}\le1$ and $\E_i\abs{\phi(i)}^2\le1$ for bounded $\phi$, while $ab$,
$a\overline b$ and every finite product of complex numbers of modulus at most one have modulus at
most one.

A lower bound for $\abs{\E_zf(z)u(z_1)v(z_2)}$ on $A\times B$, where $z=(z_1,z_2)$, or for
$\abs{\E_xf(x)\prod_iu_i(x_i)}$ on a product of a family, concerns the product of the values as
written; no value is conjugated. For $t\in\T=\R/\Z$ we write $\ee t=\exp(2\pi i\tilde t)$ for any
representative $\tilde t\in\R$ of $t$; thus $t\mapsto\ee t$ is an isomorphism of $\T$ onto the
complex numbers of modulus one, and $\ee{-P}$ is the function $x\mapsto\ee{-P(x)}$.

For $s,m\in\N$ define $q=2^s$ and $\Kx m$ by \eqref{eq:K}. For a family $\mf=(m_i)_{i\in\nset n}$ and
real numbers $D_i$, define $L$ and $M$ by \eqref{eq:LM}, where each product contains the entire
displayed factor indexed by $i$:
\begin{gather}
q=2^s,\qquad \Kx m=\min\bigl(40m+45,\,240(1+\nlog m)\bigr),\label{eq:K}\\
L=\prod_{i\in\nset n}2^{s+1}\Kx{m_i}^{s-2},\qquad M=L\prod_{i\in\nset n}2D_i.\label{eq:LM}
\end{gather}
Thus $L$ is a natural number and $M$ a real number, and in $(M+1)^{q-1}$ the product over $i$ ends
before the addition of $1$.

\begin{definition}\label{def:exponents}
For $m\in\N$ put $\dm m=\min\bigl(m+1,\,3+6\nlog m\bigr)$ and $\km m=40\dm m+5$. For $s\in\N$ and a
family $\mf=(m_i)_{i\in\nset n}$ of natural numbers put $\Lst=\prod_{i\in\nset n}2^{s+1}\km{m_i}^{s-2}$.
\end{definition}

In the Lean projects $\Kx m$ is \texttt{factorBound}, $\km m$ is \texttt{innerBound}, and $L$ and
$\Lst$ are the products inside \texttt{productExponent} and \texttt{innerProductExponent}, which
are $qL^{q-1}$ and $q\Lst^{q-1}$.

\begin{lemma}\label{lem:exponents}
For every $m\in\N$, $\km m\le\Kx m$.
\end{lemma}

\begin{proof}
Since $x\mapsto40x+5$ is increasing, $\km m=\min(40m+45,\,125+240\nlog m)$, and
$125+240\nlog m\le240(1+\nlog m)$.
\end{proof}

\subsection{Cubes, Gowers norms and polynomials}\label{sec:defs-cubes}

\begin{definition}\label{def:cube}
Let $G$ be an abelian group and $r\in\N$. Let $\cube r=\{0,1\}^{\nset r}$, let $o\in\cube r$ be the
constant map $0$, and let $\wt\omega=\card{\{i:\omega_i=1\}}$ for $\omega\in\cube r$. For
$h=(h_i)_{i\in\nset r}\in G^r$ put $\cs\omega h=\sum_{i:\,\omega_i=1}h_i$. Let $\Cj z=\overline z$
for $z\in\C$, and let $\Cj^k$ be its $k$-fold iterate, $\Cj^0$ the identity. For a family
$F=(F_\omega)_{\omega\in\cube r}$ of functions $G\to\C$, $x\in G$ and $h\in G^r$, the \emph{cube
product} is
\[
\cp Fxh=\prod_{\omega\in\cube r}\Cj^{\wt\omega}F_\omega\bigl(x+\cs\omega h\bigr).
\]
If $G$ is finite, the \emph{Gowers inner product} of $F$ is $\gi rF=\E_{x\in G}\E_{h\in G^r}\cp Fxh$,
and $\ga rf=\gi r{(f)_{\omega\in\cube r}}$ for $f\colon G\to\C$; we write $\cp fxh$ for the cube
product of the constant family $f$. The directions $h_i$ range over all of $G$, zero and repetitions
included. For $r=0$ the tuple $h$ is empty and $\cp Fxh=F_o(x)$.
\end{definition}

\begin{definition}\label{def:norm}
Let $G$ be a finite abelian group, $s\in\N$ and $f\colon G\to\C$. The \emph{$U^s$ norm} of $f$ is
\[
\unorm fs=\Bigl\lvert\E_{x\in G}\E_{h\in G^s}\prod_{\omega\in\cube s}\Cj^{\wt\omega}
f\bigl(x+\cs\omega h\bigr)\Bigr\rvert^{1/2^s}=\abs{\ga sf}^{1/2^s},
\]
the nonnegative root of the modulus of the whole cube average; for $s=0$ it is $\abs{\E_xf(x)}$.
\end{definition}

\begin{definition}\label{def:deriv}
Let $G$ be an abelian group, $a\in G$ and $f\colon G\to\C$. The \emph{multiplicative derivative} of
$f$ in the direction $a$ is $\md af(x)=f(x)\overline{f(x+a)}$.
\end{definition}

Let $G$ be a finite abelian group and $s\in\N$. A function $\Phi\colon G\to\C$ \emph{satisfies the
dual bound of order $s$} if
\begin{equation}\label{eq:dual}
\Bigl\lvert\E_{x\in G}v(x)\Phi(x)\Bigr\rvert^{2^s}\le\abs{\ga sv}\qquad\text{for every }v\colon G\to\C.
\tag{D}
\end{equation}

\begin{definition}\label{def:polynomial}
Let $G$ be an abelian group and $d\in\N$. A map $P\colon G\to\T$ is a \emph{polynomial of degree at
most $d$} if $\sum_{\omega\in\cube{d+1}}(-1)^{\wt\omega}P\bigl(x+\cs\omega h\bigr)=0$ in $\T$ for all
$x\in G$ and $h\in G^{d+1}$, the integer $(-1)^{\wt\omega}$ acting on $\T$ by multiplication. No
normalisation at $0$ is imposed.
\end{definition}

\subsection{Cube identities}\label{sec:cubes-averages}

For $e\in\{0,1\}$ and $\omega\in\cube r$, $(e,\omega)\in\cube{r+1}$ is the map with value $e$ at $0$
and $\omega_i$ at $i+1$; similarly $(a,h)\in G^{r+1}$ is the tuple with first entry $a\in G$ followed
by $h\in G^r$. For a family $F$ indexed by $\cube{r+1}$, $F^{[e]}=(F_{(e,\omega)})_{\omega\in\cube r}$
is its face with first bit $e$, and $ea$ is $a$ if $e=1$ and $0$ if $e=0$. The following identities
follow from the definitions and are used without reference: $\Cj^{k+1}z=\overline{\Cj^kz}$, and
$\Cj^k$ commutes with conjugation and with finite products, preserves the modulus and satisfies
$\Cj^k\Cj^kz=z$. Further $\wt{(e,\omega)}=e+\wt\omega$ and $\cs{(e,\omega)}{(a,h)}=ea+\cs\omega h$, a
product over $\cube{r+1}$ is the product over the vertices $(0,\omega)$ times that over the vertices
$(1,\omega)$, and splitting the cube product in this way gives, for $x,a\in G$ and $h\in G^r$,
\[
\cp F{x}{(a,h)}=\cp{F^{[0]}}xh\,\overline{\cp{F^{[1]}}{x+a}h},\qquad
\cp{F''}xh=\cp Fxh\,\overline{\cp{F'}{x+a}h},
\]
where in the second identity $F$ and $F'$ are indexed by $\cube r$ and
$F''_\omega(y)=F_\omega(y)\overline{F'_\omega(y+a)}$. Finally, on a finite group,
$\ga r{\overline f}=\overline{\ga rf}$ and $\abs{\ga r{\Cj^k\circ f}}=\abs{\ga rf}$.

\begin{lemma}\label{lem:cube}
Let $G$ be a finite abelian group, $r\in\N$ and $f\colon G\to\C$.
\begin{enumerate}[label=(\alph*)]
\item For a family $F$ of functions $G\to\C$ indexed by $\cube{r+1}$,
\[
\gi{r+1}F=\E_{a\in G}\gi r{\bigl(y\mapsto F_{(0,\omega)}(y)\overline{F_{(1,\omega)}(y+a)}\bigr)_{\omega\in\cube r}}
=\E_{h\in G^r}\Bigl(\E_{x\in G}\cp{F^{[0]}}xh\Bigr)\overline{\Bigl(\E_{y\in G}\cp{F^{[1]}}yh\Bigr)};
\]
in particular $\ga{r+1}f=\E_{a\in G}\ga r{\md af}$, and
$\ga r{\md af}=\E_{h\in G^r}\E_{x\in G}\cp fxh\,\overline{\cp f{x+a}h}$ for $a\in G$. On every abelian
group, $\md a\md bf=\md b\md af$, and $\abs{\md af(x)}\le1$ if $f$ is bounded.
\item $\ga0f=\E_xf(x)$, $\ga{r+1}f=\E_{h\in G^r}\bigl\lvert\E_{x\in G}\cp fxh\bigr\rvert^2\in\R$ and
$\ga1f=\abs{\E_xf(x)}^2$.
\item If $r\ge1$, then $\Re\ga rf\ge0$ and $\abs{\ga rf}=\Re\ga rf$. If $F$ is a family of bounded
functions indexed by $\cube r$, then $\abs{\cp Fxh}\le1$ for all $x$ and $h$ (on every abelian group)
and $\abs{\gi rF}\le1$; in particular $\abs{\ga rf}\le1$ if $f$ is bounded.
\item If $0<\delta\le\unorm fr$, then $\delta^{2^r}\le\abs{\ga rf}$; if $\eta\ge0$ and
$\eta^{2^r}\le\abs{\ga rf}$, then $\eta\le\unorm fr$.
\item $\abs{\ga rf}^2\le\abs{\ga{r+1}f}$; and if $r_0\le r$, $\eta\ge0$ and
$\eta^{2^{r_0}}\le\abs{\ga{r_0}f}$, then $\eta\le\unorm fr$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By the second splitting identity, applied to the faces, the middle expression is
$\E_a\E_y\E_h\cp{F^{[0]}}yh\,\overline{\cp{F^{[1]}}{y+a}h}$. By Fubini over $G^{r+1}=G\times G^r$ and
the first splitting identity, $\E_{h\in G^{r+1}}\cp Fxh=\E_a\E_{h\in G^r}\cp{F^{[0]}}xh\,
\overline{\cp{F^{[1]}}{x+a}h}$ for every $x$; averaging over $x$ and interchanging the averages over
$a$ and $x$ gives the first equality. For the second, take $\cp{F^{[0]}}xh$ out of the average over
$a$ and use $\E_a\overline{\cp{F^{[1]}}{x+a}h}=\overline{\E_y\cp{F^{[1]}}yh}$, by translation
invariance; then average over $x$. For the constant family,
$F_{(0,\omega)}(y)\overline{F_{(1,\omega)}(y+a)}=\md af(y)$, which gives the formula for
$\ga{r+1}f$, and the formula for $\ga r{\md af}$ is the second splitting identity with $F=F'=f$ after
interchanging the averages over $x$ and $h$. Finally
$\md a\md bf(x)=f(x)\overline{f(x+b)}\,\overline{f(x+a)}f(x+a+b)$ is symmetric in $a$ and $b$, and it
is bounded if $f$ is.

(b) For $r=0$ the cube product is $f(x)$ and $G^0$ has one element. The second formula is the
second formula of (a) for the constant family, with $z\overline z=\abs z^2$, and the third is its
case $r=0$.

(c) For $r\ge1$, (b) shows that $\ga rf$ is an average of squares of real numbers, hence a
nonnegative real number. Every factor of a cube product of bounded functions has modulus at most
one, since $\Cj^k$ preserves the modulus, and the bounds follow for the product and its averages.

(d) Put $N=2^r$, so that $\unorm fr=y^{1/N}$ with $y=\abs{\ga rf}\ge0$. Raising
$0<\delta\le y^{1/N}$ to the natural power $N$ gives $\delta^N\le y$. Conversely
$\eta=(\eta^N)^{1/N}\le y^{1/N}$, since $y\mapsto y^{1/N}$ is increasing on $[0,\infty)$.

(e) By (b), $\abs{\ga{r+1}f}=\E_h\abs{\E_x\cp fxh}^2$, and interchanging the averages in $\ga rf$
and the triangle inequality give $\abs{\ga rf}\le\E_h\abs{\E_x\cp fxh}$; squaring and Cauchy--Schwarz
give the first assertion. By induction on $r\ge r_0$ with the first assertion,
$\eta^{2^r}\le\abs{\ga rf}$, and (d) gives $\eta\le\unorm fr$.
\end{proof}

\subsection{A single free vertex}\label{sec:cubes-vertex}

The arguments of \cref{sec:manyfactor,sec:inverse} use the Gowers--Cauchy--Schwarz inequality in the form in which one
member of the family is arbitrary, and the dual bound \eqref{eq:dual} that it produces.

\begin{lemma}\label{lem:free-vertex}
Let $G$ be a finite abelian group, $t\in\N$, $\nu\in\cube{t+1}$ and $F$ a family of functions
$G\to\C$ indexed by $\cube{t+1}$ such that $F_\omega$ is bounded for every $\omega\ne\nu$. Then
\[
\abs{\gi{t+1}F}^{2^{t+1}}\le\abs{\ga{t+1}{F_\nu}} .
\]
\end{lemma}

\begin{proof}
Write $\nu=(e,\nu')$ with $e=\nu_0$. Since $(1-e,\omega)\ne\nu$ for every $\omega\in\cube t$, the
face $F^{[1-e]}$ consists of bounded functions. Put $b_j(h)=\E_x\cp{F^{[j]}}xh$ for $j\in\{0,1\}$ and
$h\in G^t$. By \cref{lem:cube}(a), $\gi{t+1}F=\E_hb_0(h)\overline{b_1(h)}$, and
$\abs{b_{1-e}(h)}\le1$ by \cref{lem:cube}(c). By the triangle inequality and Cauchy--Schwarz,
\begin{equation}\tag{$\ast$}
\abs{\gi{t+1}F}^2\le\Bigl(\E_h\abs{b_e(h)}\Bigr)^2\le X:=\E_{h\in G^t}\abs{b_e(h)}^2
=\E_{a\in G}\gi t{\bigl(\md aF_{(e,\omega)}\bigr)_{\omega\in\cube t}},
\end{equation}
where the last equality is \cref{lem:cube}(a) for the family whose two faces both equal $F^{[e]}$.

We prove the lemma by induction on $t$. For $t=0$ the cube product of dimension $0$ of $F^{[e]}$ is
$F_\nu(x)$, so $X=\abs{\E_xF_\nu(x)}^2=\abs{\ga1{F_\nu}}$ by \cref{lem:cube}(b). Suppose the lemma
holds for $t$, and let $F$ be indexed by $\cube{t+2}$. Put
$Y(a)=\gi{t+1}{(\md aF_{(e,\omega)})_{\omega\in\cube{t+1}}}$. For $\omega\ne\nu'$ the function
$F_{(e,\omega)}$ is bounded, and so is $\md aF_{(e,\omega)}$; the member at $\nu'$ is $\md aF_\nu$. The
induction hypothesis and \cref{lem:cube}(c) give
$\abs{Y(a)}^{2^{t+1}}\le\abs{\ga{t+1}{\md aF_\nu}}=\Re\ga{t+1}{\md aF_\nu}$. By $(\ast)$ for
$t+1$, the triangle inequality and the power-mean inequality,
\[
\abs{\gi{t+2}F}^{2^{t+2}}\le X^{2^{t+1}}\le\Bigl(\E_a\abs{Y(a)}\Bigr)^{2^{t+1}}\le\E_a\abs{Y(a)}^{2^{t+1}}
\le\E_a\Re\ga{t+1}{\md aF_\nu}=\Re\ga{t+2}{F_\nu}=\abs{\ga{t+2}{F_\nu}},
\]
the last two equalities by \cref{lem:cube}(a) and (c).
\end{proof}

Without any boundedness hypothesis, the Cauchy--Schwarz inequality gives
$\abs{\gi{t+1}F}^2\le\abs{\gi{t+1}{F'}}\,\abs{\gi{t+1}{F''}}$, where $F'_\omega=F_{\omega'}$ and $F''_\omega=F_{\omega''}$ for the
vertices $\omega'$ and $\omega''$ obtained from $\omega$ by setting its bit of index $0$ equal to $0$
and to $1$ respectively. Since
$\gi{t+1}F$ is invariant under permutations of the coordinates, the same holds for every bit, and
applying it to the bits one at a time gives, for every family $F$ of functions $G\to\C$ indexed by
$\cube{t+1}$, the Gowers--Cauchy--Schwarz inequality
$\abs{\gi{t+1}F}^{2^{t+1}}\le\prod_{\omega\in\cube{t+1}}\abs{\ga{t+1}{F_\omega}}$.

\begin{definition}\label{def:dual}
Let $G$ be a finite abelian group, $s\in\N$, $F$ a family of functions $G\to\C$ indexed by
$\cube s$ and $\nu\in\cube s$. The \emph{dual function} of $F$ at $\nu$ is
\[
\dualf\nu F(y)=\E_{h\in G^s}\prod_{\omega\in\cube s,\ \omega\ne\nu}\Cj^{\wt\omega}
F_\omega\bigl(y-\cs\nu h+\cs\omega h\bigr).
\]
\end{definition}

\begin{lemma}\label{lem:dual}
Let $G$ be a finite abelian group, $s\in\N$, $F$ a family of functions $G\to\C$ indexed by
$\cube s$ and $\nu\in\cube s$.
\begin{enumerate}[label=(\alph*)]
\item $\gi sF=\E_{y\in G}\Cj^{\wt\nu}F_\nu(y)\,\dualf\nu F(y)$.
\item For every $w\colon G\to\C$, the family $F'$ obtained from $F$ by replacing $F_\nu$ with $w$
satisfies $\dualf\nu{F'}=\dualf\nu F$.
\item If $F_\omega$ is bounded for every $\omega\ne\nu$, then $\abs{\dualf\nu F(y)}\le1$ for every
$y\in G$.
\item If $s\ge1$ and $F_\omega$ is bounded for every $\omega\ne\nu$, then $\dualf\nu F$ satisfies the
dual bound \eqref{eq:dual} of order $s$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For fixed $h$, translation invariance gives $\E_x\cp Fxh=\E_y\cp F{y-\cs\nu h}h$; the factor at
$\nu$ of $\cp F{y-\cs\nu h}h$ is $\Cj^{\wt\nu}F_\nu(y)$ and the product of the others is the integrand
of $\dualf\nu F(y)$. Interchanging the averages over $y$ and $h$ gives (a).

(b) $\dualf\nu F$ involves only the members at $\omega\ne\nu$. (c) Every factor of the product has
modulus at most one.

(d) Let $v\colon G\to\C$ and let $F'$ be obtained from $F$ by replacing $F_\nu$ with
$\Cj^{\wt\nu}\circ v$. By (a), (b) and $\Cj^{\wt\nu}\Cj^{\wt\nu}z=z$,
$\gi s{F'}=\E_yv(y)\,\dualf\nu F(y)$. By \cref{lem:free-vertex} for $F'$ and $\nu$, with $s=t+1$,
$\abs{\gi s{F'}}^{2^s}\le\abs{\ga s{\Cj^{\wt\nu}\circ v}}=\abs{\ga sv}$.
\end{proof}

\subsection{Products and Fourier analysis}\label{sec:cubes-fourier}

Let $r\in\N$. If $\epsilon\colon G\to G'$ is an isomorphism of finite abelian groups, then
\begin{equation}\label{eq:iso}
\ga r{f\circ\epsilon}=\ga rf\quad\text{and}\quad\E_{x\in G}\phi(\epsilon(x))=\E_{y\in G'}\phi(y)
\qquad\text{for all }f,\phi\colon G'\to\C,
\end{equation}
since $\epsilon(x+\cs\omega h)=\epsilon(x)+\cs\omega{\epsilon\circ h}$ and the maps $x\mapsto\epsilon(x)$
and $h\mapsto\epsilon\circ h$ are bijections. For abelian groups $A$ and $B$ and $h\in(A\times B)^r$
with $h_i=(h^1_i,h^2_i)$, the projections are additive, so
$\cs\omega h=(\cs\omega{h^1},\cs\omega{h^2})$. Hence, if $A$ and $B$ are finite, $u\colon A\to\C$,
$w\colon B\to\C$ and $(u\otimes w)(a,b)=u(a)w(b)$, then
$\cp{u\otimes w}zh=\cp u{z_1}{h^1}\,\cp w{z_2}{h^2}$ for $z=(z_1,z_2)$, because $\Cj^k$ is
multiplicative, and averaging over $z\in A\times B$ and over $h\leftrightarrow(h^1,h^2)$ by Fubini gives
\begin{equation}\label{eq:tensor}
\ga r{u\otimes w}=\ga ru\,\ga rw .
\end{equation}

Let $G$ be a finite abelian group. A \emph{character} of $G$ is a map $\chi\colon G\to\C$ with
$\chi(0)=1$ and $\chi(x+y)=\chi(x)\chi(y)$. The characters form a finite abelian group $\dualg G$,
written additively: $(\psi+\chi)(x)=\psi(x)\chi(x)$, $(-\chi)(x)=\chi(-x)$, and $0$ is the constant
function $1$. A character of any abelian group, defined in the same way, turns finite sums into
products. The \emph{Fourier coefficient} of $\phi\colon G\to\C$ at $\chi\in\dualg G$ is
$\fc\phi(\chi)=\E_{x\in G}\phi(x)\overline{\chi(x)}$. Since $\chi(-x)=\overline{\chi(x)}$, we have
$\overline{\chi(x)}\chi(y)=\chi(y-x)$; since $\sum_{\chi\in\dualg G}\chi(a)$ is $\card G$ for $a=0$
and $0$ otherwise, and $\E_t\chi(t)$ is $1$ for $\chi=0$ and $0$ otherwise, the orthogonality
relations follow: $\sum_\chi\overline{\chi(x)}\chi(y)$ is $\card G$ if $x=y$ and $0$ otherwise, and
$\E_t\psi(t)\overline{\chi(t)}$ is $1$ if $\psi=\chi$ and $0$ otherwise. For $\phi\colon G\to\C$,
$y,t\in G$ and $c\colon\dualg G\to\C$ they give
\begin{gather}
\phi(y)=\sum_{\chi\in\dualg G}\fc\phi(\chi)\chi(y),\label{eq:inversion}\\
\begin{gathered}
\sum_\chi\fc\phi(\chi)\overline{\fc\phi(\chi)}=\E_x\phi(x)\overline{\phi(x)},\qquad
\sum_\chi\abs{\fc\phi(\chi)}^2=\E_x\abs{\phi(x)}^2,\\
\E_t\Bigl\lvert\sum_\chi c(\chi)\chi(t)\Bigr\rvert^2=\sum_\chi\abs{c(\chi)}^2,
\end{gathered}\label{eq:parseval}\\
\E_x\phi(x+t)\overline{\phi(x)}=\sum_\chi\abs{\fc\phi(\chi)}^2\chi(t).\label{eq:shift}
\end{gather}
Indeed, \eqref{eq:inversion} follows by expanding $\fc\phi(\chi)$ and summing over $\chi$ first with
the first relation; the first two identities of \eqref{eq:parseval} follow by inserting the conjugate
of \eqref{eq:inversion} at $x$ into $\E_x\phi(x)\overline{\phi(x)}$, and the third by expanding the
square and using the second relation; and \eqref{eq:shift} follows by inserting
\eqref{eq:inversion} at $x+t$ and using $\chi(x+t)=\chi(x)\chi(t)$, since then the average over
$x$ that remains is $\E_x\chi(x)\overline{\phi(x)}=\overline{\fc\phi(\chi)}$.

At order two these identities give, for every $f\colon G\to\C$,
\begin{equation}\label{eq:order-two}
\Re\ga2f=\sum_{\psi\in\dualg G}\abs{\fc f(\psi)}^4 .
\end{equation}
Indeed $\ga2f=\E_a\abs{\E_x\md af(x)}^2$ by \cref{lem:cube}(a),(b), and $\E_x\md af(x)$ is the
conjugate of $\E_xf(x+a)\overline{f(x)}=\sum_\chi\abs{\fc f(\chi)}^2\chi(a)$ by \eqref{eq:shift}; the
third identity of \eqref{eq:parseval} with $c(\chi)=\abs{\fc f(\chi)}^2$ gives
\eqref{eq:order-two}. Consequently, if $f$ is bounded and $\delta$ is a real number
with $0<\delta\le\unorm f2$, then some character $\psi$ of $G$ satisfies
$\delta^2\le\abs{\E_xf(x)\overline{\psi(x)}}$: for $\psi$ with $\abs{\fc f(\psi)}$ largest,
\cref{lem:cube}(d),(c), \eqref{eq:order-two} and \eqref{eq:parseval} give
$\delta^4\le\Re\ga2f\le\abs{\fc f(\psi)}^2\sum_\chi\abs{\fc f(\chi)}^2
=\abs{\fc f(\psi)}^2\E_x\abs{f(x)}^2\le\abs{\fc f(\psi)}^2$.

\section{Additive energy and a large fibre}\label{sec:energy}

This section proves the combinatorial input of the two-factor theorem. Its final result,
\cref{prop:fibre}, says that a map $\beta\colon A\to\Gamma$ whose graph has large additive energy on
a finite set $H\subseteq A$ is constant on a large part of $H$, with a loss that depends on $m$ only
through the exponent $\dm m$ of \cref{def:exponents}, provided that $mA=0$ and multiplication by $m$
is injective on $\Gamma$. It is applied in \cref{lem:concentration} with $\Gamma$ the group of
characters of the second factor. The proof passes through a quantitative form of the
Balog--Szemer\'edi--Gowers theorem (\cref{prop:bsg}), proved here by counting walks of length four
in a bipartite graph, and through the Pl\"unnecke--Ruzsa inequalities and the Ruzsa covering lemma
for finite sets as they are proved in Mathlib.

In this section the groups are abelian groups that need not be finite, and every set that is
counted is a finite subset. For finite subsets $X$ and $Y$ of an abelian group we write
$X+Y=\{x+y:x\in X,\ y\in Y\}$ and $X-Y=\{x-y:x\in X,\ y\in Y\}$; for $k\in\N$ we write $kX$ for the
$k$-fold sumset, so that $0X=\{0\}$ and $(k+1)X=X+kX$; and for $m\in\N$ we write
$m\cdot X=\{mx:x\in X\}$. Inequalities between cardinalities and real numbers are inequalities of
real numbers.

\subsection{A quantitative Balog--Szemer\'edi--Gowers argument}\label{sec:energy-bsg}

For a finite subset $\Lambda$ of an abelian group $Z$, the \emph{additive energy} $\energy\Lambda$ is
the number of $((x,y),(z,w))\in(\Lambda\times\Lambda)\times(\Lambda\times\Lambda)$ with $x-y=z-w$.
The argument below follows the popular differences and common neighbourhoods of
\cite[Lemma~11 and Proposition~12, pp.~540--541]{GowersFour}.

\begin{proposition}\label{prop:bsg}
Let $Z$ be an abelian group, $\Lambda\subseteq Z$ a finite subset, $N\in\N$ and $\eta\in\R$ with
$0<N$ and $0<\eta$, and suppose that $\card\Lambda\le N$ and $\eta N^3\le\energy\Lambda$. Then there is
a subset $P\subseteq\Lambda$ with
\[
\frac{\eta N}8\le\card P\qquad\text{and}\qquad\card{P-P}\le\frac{2^{21}}{\eta^9}N .
\]
\end{proposition}

\begin{proof}
For $d\in Z$ let $\rep\Lambda d$ be the number of $(x,y)\in\Lambda\times\Lambda$ with $x-y=d$, and for a
finite $D\subseteq Z$ let $n(D)$ be the number of $(x,y)\in\Lambda\times\Lambda$ with $x-y\in D$.

Step 1: popular differences. Counting pairs and pairs of pairs according to their difference, which
lies in $\Lambda-\Lambda$, gives
\[
\energy\Lambda=\sum_{d\in\Lambda-\Lambda}\rep\Lambda d^2,\qquad
\sum_{d\in\Lambda-\Lambda}\rep\Lambda d=\card\Lambda^2\le N^2,\qquad
n(D)=\sum_{d\in D}\rep\Lambda d ,
\]
and $\rep\Lambda d\le\card\Lambda\le N$, since $x$ determines $y$ in a pair with difference $d$. Let
$D=\{d\in\Lambda-\Lambda:\eta N/2\le\rep\Lambda d\}$. Every element of $D$ contributes at least
$\eta N/2$ to the second sum, so $\card D\le2N/\eta$. The $d\notin D$ contribute at most
$(\eta N/2)\sum_d\rep\Lambda d\le\eta N^3/2$ to the first sum, since $\rep\Lambda d^2\le(\eta N/2)\rep\Lambda d$
for them; hence $\eta N^3/2\le\sum_{d\in D}\rep\Lambda d^2\le N\,n(D)$, that is,
$\eta N^2/2\le n(D)$.

Step 2: a dense neighbourhood. For $b\in Z$ let $\nb b=\{a\in\Lambda:a-b\in D\}$ be the
\emph{neighbourhood} of $b$, and for $x,y\in Z$ let $\codeg xy$, the \emph{codegree}, be the number of
$b\in\Lambda$ with $x-b\in D$ and $y-b\in D$; it is symmetric in $x$ and $y$. Counting the pairs
$(x,b)\in\Lambda\times\Lambda$ with $x-b\in D$ for each $b$ gives $\sum_{b\in\Lambda}\card{\nb b}=n(D)$.
Since $n(D)>0$, the set $\Lambda$ is nonempty, and the Cauchy--Schwarz inequality and $\card\Lambda\le N$
give $(\eta N^2/2)^2\le N\sum_{b\in\Lambda}\card{\nb b}^2$, so that
$\sum_{b\in\Lambda}\card{\nb b}^2\ge\eta^2N^3/4$. Put $\theta=\eta^2N/128$ and let $X_b$ be the number
of $(x,y)\in\nb b\times\nb b$ with $\codeg xy<\theta$. Interchanging the sums over $b$ and over
$(x,y)\in\Lambda\times\Lambda$, a pair with $\codeg xy<\theta$ is counted for exactly $\codeg xy$
values of $b$, so that
\[
\sum_{b\in\Lambda}X_b=\sum_{\substack{(x,y)\in\Lambda\times\Lambda\\\codeg xy<\theta}}\codeg xy
\le\card\Lambda^2\theta\le\frac{\eta^2N^3}{128} .
\]
Hence $\sum_{b\in\Lambda}(\card{\nb b}^2-16X_b)\ge\eta^2N^3/4-\eta^2N^3/8=\eta^2N^3/8
\ge\card\Lambda\,\eta^2N^2/8$, and there is $b\in\Lambda$ with
\[
\frac{\eta^2N^2}8\le\card S^2-16X,\qquad\text{where }S=\nb b\text{ and }X=X_b .
\]

Step 3: pruning and walks. For $x\in S$ let $\lambda(x)$ be the number of $y\in S$ with
$\codeg xy<\theta$. Then $\sum_{x\in S}\lambda(x)=X$, and the inequality of Step~2 gives
$\card S>0$ and $X\le\card S^2/16$. Let $P=\{x\in S:\lambda(x)\le\card S/4\}$. The elements of
$S\setminus P$ have $\lambda(x)>\card S/4$, so $(\card S-\card P)\card S/4\le X\le(\card S/4)^2$, and
$\card P\ge3\card S/4$. Let $x,x'\in P$ and let $W$ be the set of $w\in S$ with $\codeg xw\ge\theta$
and $\codeg w{x'}\ge\theta$. Every $w\in S\setminus W$ has $\codeg xw<\theta$ or $\codeg{x'}w<\theta$,
so $\card S\le\card W+\lambda(x)+\lambda(x')\le\card W+\card S/2$, and $\card W\ge\card S/2$. Consider
the triples $(w,b,b')\in W\times\Lambda\times\Lambda$ with
\[
x-b\in D,\qquad w-b\in D,\qquad w-b'\in D,\qquad x'-b'\in D,
\]
that is, the walks $x,b,w,b',x'$ of length four in the bipartite graph in which $a$ and $b$ are joined
when $a-b\in D$, with middle vertex in $W$; repetitions are allowed. For fixed $w$ the conditions on
$b$ and on $b'$ are independent, so there are $\sum_{w\in W}\codeg xw\,\codeg w{x'}\ge\card W\theta^2$
of them. The map $(w,b,b')\mapsto(x-b,\,w-b,\,w-b',\,x'-b')$ sends them into the set of
$q\in D^4$ with $q_1-q_2+q_3-q_4=x-x'$, and it is injective, since the first entry determines $b$,
then the second $w$ and the third $b'$. Writing $n_4(z)$ for the number of $q\in D^4$ with
$q_1-q_2+q_3-q_4=z$, we obtain $n_4(z)\ge(\card S/2)\theta^2$ for every $z\in P-P$, and summing over
$z\in P-P$,
\[
\card{P-P}\,\frac{\card S}2\theta^2\le\sum_{z\in P-P}n_4(z)\le\card D^4 .
\]

Step 4: the constants. We have $P\subseteq S\subseteq\Lambda$. By the inequality of Step~2,
$\card S^2\ge\eta^2N^2/8>(\eta N/4)^2$, so $\card S\ge\eta N/4$, $\card P\ge3\eta N/16\ge\eta N/8$ and
$\card S/2\ge\eta N/8$. With $\card D\le2N/\eta$ the last display gives
\[
\card{P-P}\cdot\frac{\eta N}8\Bigl(\frac{\eta^2N}{128}\Bigr)^2\le\Bigl(\frac{2N}\eta\Bigr)^4,
\qquad\text{hence}\qquad
\card{P-P}\le\frac{2^4N^4}{\eta^4}\cdot\frac{2^3\cdot2^{14}}{\eta^5N^3}=\frac{2^{21}}{\eta^9}N .
\qedhere
\]
\end{proof}

\subsection{Bounding the number of frequencies}\label{sec:energy-fibre}

\Cref{prop:bsg} is applied to the graph of a map. To turn the small difference set of a dense part
of the graph into a bound on the number of values of the map, we compare the sumset of that part
with a dilate of itself. The following covering lemma bounds the dilates $j\cdot P$ with a cost that
grows with the number of binary digits of $j$.

\begin{lemma}\label{lem:cover}
Let $G$ be an abelian group and $P,T\subseteq G$ finite subsets with $P$ nonempty and
$3P-2P\subseteq T+(P-P)$. Then for every $j\in\N$ there is a finite subset $F\subseteq G$ with
$\card F\le\card T^{\nlog j}$ and $jp\in F+(P-P)$ for every $p\in P$.
\end{lemma}

\begin{proof}
Fix $p_0\in P$ and use strong induction on $j$. For $j=0$ take $F=\{0\}$, and for $j=1$ take
$F=\{p_0\}$; then $\card F=1=\card T^0$, $0p=0+(p_0-p_0)$ and $p=p_0+(p-p_0)$. Let $j\ge2$ and
write $j=2r+e$ with $r=\fl{j/2}$ and $e\in\{0,1\}$. Then $r<j$ and $\nlog j=\nlog r+1$, and the
induction hypothesis gives a finite $F_r$ with $\card{F_r}\le\card T^{\nlog r}$ and
$rp\in F_r+(P-P)$ for every $p\in P$. Put $c=p_0$ if $e=0$ and $c=0$ if $e=1$, and
$F=\{2f-c:f\in F_r\}+T$, so that $\card F\le\card{F_r}\card T\le\card T^{\nlog j}$. Let $p\in P$ and
write $rp=f+x-y$ with $f\in F_r$ and $x,y\in P$. The element $ep+c$ is $p_0$ or $p$, so it lies in
$P$; hence $2x+(ep+c)-2y\in3P-2P$, and we may write it as $t+z$ with $t\in T$ and $z\in P-P$. Then
$2f-c+t\in F$ and $(2f-c+t)+z=2(f+x-y)+ep=jp$.
\end{proof}

Sanders \cite[Proposition~1.4, pp.~3--4]{SandersBoolean} bounds the additive energy of a set
$\Gamma\subseteq G_1\times G_2$ on which both coordinate projections are injective, through Claims 1 to 3
of its proof (pp.~4--5) and the dilate estimate \cite[Lemma~2.1, p.~5]{SandersBoolean}, which bounds a sumset with the
dilate of a set by a factor $n\in\N$ at the cost of the power $\fl{\log_2n}$ of a doubling constant. In \cref{prop:fibre} only the first projection is injective, and its proof
bounds the number of distinct second coordinates on a dense subset of the graph, which gives a large
fibre.

\begin{proposition}\label{prop:fibre}
Let $A$ and $\Gamma$ be abelian groups and $m\in\N$, and suppose that $ma=0$ for every $a\in A$ and
that $\gamma=0$ for every $\gamma\in\Gamma$ with $m\gamma=0$. Let $H\subseteq A$ be a finite subset and
$\beta\colon A\to\Gamma$ a map, and let the \emph{graph energy} $\gE H\beta$ be the number of
$((a,b),(c,d))\in(H\times H)\times(H\times H)$ with $a-b=c-d$ and $\beta(a)-\beta(b)=\beta(c)-\beta(d)$.
Let $N\in\N$ and $\eta\in\R$ with $0<N$ and $0<\eta$, and suppose that $\card H\le N$ and
$\eta N^3\le\gE H\beta$. Then there is $\gamma\in\Gamma$ with
\begin{equation}\label{eq:fibre}
\frac\eta8\Bigl(\frac{\eta^{10}}{2^{24}}\Bigr)^{\dm m}N\le\card{\{h\in H:\beta(h)=\gamma\}} .
\tag{F}
\end{equation}
\end{proposition}

\begin{proof}
Let $\Lambda=\{(h,\beta(h)):h\in H\}\subseteq A\times\Gamma$ be the graph of $\beta$ over $H$; an element
$p$ of $\Lambda$ has $p_1\in H$ and $p_2=\beta(p_1)$. Differences in $A\times\Gamma$ are computed
coordinatewise, so the coordinatewise graph map $h\mapsto(h,\beta(h))$, applied to each of the four
entries, is a bijection from the set counted by $\gE H\beta$ onto the set counted by
$\energy\Lambda$, with inverse taking first coordinates. Hence $\energy\Lambda=\gE H\beta$.

Step 1: a dense part of the graph. We have $\card\Lambda\le\card H\le N$ and
$\eta N^3\le\energy\Lambda$. By \cref{prop:bsg} there is $P\subseteq\Lambda$ with $\eta N/8\le\card P$
and $\card{P-P}\le2^{21}N/\eta^9$; in particular $P$ is nonempty. Two elements $p,p'\in P$ with
$p_1=p'_1$ are equal, since $p_2=\beta(p_1)=\beta(p'_1)=p'_2$. Put $\kappa=\card{P-P}/\card P$. Then
\[
0\le\kappa\le\frac{2^{21}N}{\eta^9\card P}\le\frac{2^{21}N}{\eta^9}\cdot\frac8{\eta N}
=\frac{2^{24}}{\eta^{10}} .
\]

Step 2: two bounds on the number of second coordinates. Let $\pi_2(P)=\{p_2:p\in P\}$. Since $ma=0$
for every $a\in A$, we have $m\cdot P=\{(0,m\gamma):\gamma\in\pi_2(P)\}$, and $\gamma\mapsto(0,m\gamma)$
is injective by the hypothesis on $\Gamma$, so $\card{m\cdot P}=\card{\pi_2(P)}$. The addition map
$P\times(m\cdot P)\to P+m\cdot P$ is injective: if $p+mr=p'+mr'$ with $p,p',r,r'\in P$, the first
coordinates give $p_1=p'_1$, hence $p=p'$ by Step 1, and then $mr=mr'$. Therefore
\[
\card{P+m\cdot P}=\card P\,\card{\pi_2(P)} .
\]
The Pl\"unnecke--Ruzsa inequalities, applied with both sets equal to $P$, give
$\card{aP}\le\kappa^a\card P$ and $\card{aP-bP}\le\kappa^{a+b}\card P$ for all $a,b\in\N$.

First bound. Since $P+m\cdot P\subseteq P+mP=(m+1)P$, the identity above gives
$\card P\,\card{\pi_2(P)}\le\kappa^{m+1}\card P$, hence $\card{\pi_2(P)}\le\kappa^{m+1}$.

Second bound. Since $(3P-2P)+P=4P-2P$, we have $\card{(3P-2P)+P}\le\kappa^6\card P$. The Ruzsa
covering lemma, applied to $3P-2P$ and the nonempty set $P$, gives $T\subseteq3P-2P$ with
$\card T\le\kappa^6$ and $3P-2P\subseteq T+(P-P)$. By \cref{lem:cover} with $j=m$ there is a finite
$F$ with $\card F\le\card T^{\nlog m}\le\kappa^{6\nlog m}$ and $mp'\in F+(P-P)$ for every $p'\in P$.
For $p,p'\in P$ write $mp'=f+x-y$ with $f\in F$ and $x,y\in P$; then $p+mp'=f+((p+x)-y)$ with
$p+x\in2P$ and $y\in P$. Hence $P+m\cdot P\subseteq F+(2P-1P)$, and
\[
\card P\,\card{\pi_2(P)}\le\card F\,\card{2P-1P}\le\kappa^{6\nlog m}\kappa^3\card P,
\qquad\text{so}\qquad\card{\pi_2(P)}\le\kappa^{3+6\nlog m}.
\]
Since $\dm m$ is one of $m+1$ and $3+6\nlog m$ (\cref{def:exponents}), one of the two bounds reads
$\card{\pi_2(P)}\le\kappa^{\dm m}$, and so $\card{\pi_2(P)}\le R$ with
$R=(2^{24}/\eta^{10})^{\dm m}>0$.

Step 3: a large fibre. The fibres $\{p\in P:p_2=\gamma\}$, $\gamma\in\pi_2(P)$, partition the nonempty
set $P$, so one of them has at least $\card P/\card{\pi_2(P)}$ elements. The first projection maps it
injectively, by Step 1, into $\{h\in H:\beta(h)=\gamma\}$. Hence
\[
\frac{\eta N}8\le\card P\le\card{\pi_2(P)}\,\card{\{p\in P:p_2=\gamma\}}
\le R\,\card{\{h\in H:\beta(h)=\gamma\}},
\]
and division by $R=(\eta^{10}/2^{24})^{-\dm m}$ gives \eqref{eq:fibre}.
\end{proof}

\section{Rectangles and the two-factor theorem}\label{sec:twofactor}

This section proves \cref{thm:two-factor}. Throughout, $A$ and $B$ are finite abelian groups and
$g\colon A\times B\to\C$; the characters of $A$ and $B$ form the groups $\dualg A$ and $\dualg B$ on
which the Fourier coefficients of \cref{sec:cubes-fourier} are defined, written additively, so that
$0$ is the trivial character, $(\psi-\chi)(t)=\psi(t)\overline{\chi(t)}$ and $(m\gamma)(b)=\gamma(b)^m$. In
\cref{sec:twofactor-rectangle} we expand the rectangle coefficients of $g$ in the characters of both
factors (\cref{lem:box}). The restricted cube inequality gives $\Re\ga3g\le\boxm g$. For higher orders
we use the corresponding restricted averages $\bd rg$. \Cref{sec:twofactor-power} proves
\eqref{eq:tensor-power}, and \cref{sec:twofactor-descent} applies it $s-2$ times (\cref{prop:descent}),
which gives \cref{lem:cut}, \cref{thm:two-factor} and \cref{cor:four-cycle}.

\subsection{The rectangle in two Fourier bases}\label{sec:twofactor-rectangle}

For $a\in A$ and $t\in B$ the \emph{rectangle coefficient} of $g$ is
$\boxc gat=\E_{z\in A\times B}\md{(0,t)}\bigl(\md{(a,0)}g\bigr)(z)$, and
\[
\boxa g=\E_{a\in A}\E_{t\in B}\boxc gat\in\C,\qquad
\boxm g=\E_{a\in A}\E_{t\in B}\abs{\boxc gat}^2\in\R .
\]
For $x,a\in A$ and $y,t\in B$ the \emph{vertical derivative} $\vd gyt\colon A\to\C$ and the
\emph{horizontal derivative} $\hd gxa\colon B\to\C$ are
\[
\vd gyt(x)=g(x,y)\overline{g(x,y+t)},\qquad\hd gxa(y)=g(x+a,y)\overline{g(x,y)},
\]
and for $\chi\in\dualg B$ and $\xi\in\dualg A$ the \emph{Fourier weight} of $g$ and its counterpart in
$A$ are the real numbers
\[
\fw ga\chi=\E_{x\in A}\bigl\lvert\fc{\hd gxa}(\chi)\bigr\rvert^2,\qquad
\pw t\xi=\E_{y\in B}\bigl\lvert\fc{\vd gyt}(\xi)\bigr\rvert^2 ;
\]
$\pw t\xi$ is an abbreviation, which depends on $g$. The two derivatives are oriented oppositely, the
shifted value conjugated in $\vd gyt$ and unconjugated in $\hd gxa$. This makes the integrand of
\cref{lem:box}(a) equal to $\hd gxa(y+t)\overline{\hd gxa(y)}$ and the product
$\hd gxa(y)\overline{\hd gxa(y+t)}$ equal to $\vd gyt(x+a)\overline{\vd gyt(x)}$, so that both
expansions below carry the characters $\chi(t)$ and $\xi(a)$ themselves.

\begin{lemma}\label{lem:box}
Let $A$ and $B$ be finite abelian groups, $g\colon A\times B\to\C$, $a\in A$, $t\in B$ and
$\chi\in\dualg B$.
\begin{enumerate}[label=(\alph*)]
\item $\boxc gat=\E_{x\in A}\E_{y\in B}\,g(x,y)\,\overline{g(x+a,y)}\,\overline{g(x,y+t)}\,g(x+a,y+t)$.
\item $\boxa g=\E_{y\in B}\E_{t'\in B}\bigl\lvert\E_{x\in A}\vd g{y}{t'}(x)\bigr\rvert^2$; in
particular $\boxa g=\Re\boxa g$ and $\Re\boxa g\ge0$.
\item $\fw ga\chi\ge0$, $\boxc gat=\sum_{\psi\in\dualg B}\fw ga\psi\,\psi(t)$ and
$\E_{t'\in B}\abs{\boxc ga{t'}}^2=\sum_{\psi\in\dualg B}\fw ga\psi^2$.
\item $\fw ga\chi=\E_{y\in B}\E_{t'\in B}\chi(t')\sum_{\xi\in\dualg A}
\bigl\lvert\fc{\vd g{y}{t'}}(\xi)\bigr\rvert^2\xi(a)$, and $\E_{a'\in A}\fw g{a'}\chi\le\Re\boxa g$.
\item If $g$ is bounded, then there are bounded $u\colon A\to\C$ and $v\colon B\to\C$ with
$\Re\boxa g\le\abs{\E_{z\in A\times B}g(z)u(z_1)v(z_2)}$; moreover $\abs{\hd gxa(y)}\le1$ for all
$x\in A$ and $y\in B$, $\sum_{\psi\in\dualg B}\fw ga\psi\le1$ and $\sum_{\xi\in\dualg A}\pw t\xi\le1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $z=(x,y)$, $\md{(a,0)}g(z)=g(x,y)\overline{g(x+a,y)}$, and applying $\md{(0,t)}$ gives the
displayed integrand; the average over $A\times B$ is the iterated average by Fubini.

(b) Insert (a) into the definition of $\boxa g$ and interchange the averages by Fubini. For fixed
$y,t'$ the integrand is $V(x)\overline{V(x+a)}$ with $V=\vd g{y}{t'}$, and by translation invariance
$\E_x\E_aV(x)\overline{V(x+a)}=\E_x\E_{x'}V(x)\overline{V(x')}=\abs{\E_xV(x)}^2$. An average of
squares of moduli is a nonnegative real number.

(c) $\fw ga\chi$ is an average of squares. Fix $x$ and put $\phi=\hd gxa$. Then
$\phi(y+t)\overline{\phi(y)}$ is the integrand of (a) at $(x,y)$, and the shift identity
\eqref{eq:shift} on $B$ gives
$\E_y\phi(y+t)\overline{\phi(y)}=\sum_\psi\abs{\fc\phi(\psi)}^2\psi(t)$. Averaging over $x$ gives the
expansion of $\boxc gat$, and Parseval's identity \eqref{eq:parseval} for the coefficients
$\fw ga\psi$, which are real, gives the mean square.

(d) Fix $x$ and put $\phi=\hd gxa$. Expanding $\abs{\fc\phi(\chi)}^2=\fc\phi(\chi)\overline{\fc\phi(\chi)}$
and translating $y'=y+t'$ gives
$\abs{\fc\phi(\chi)}^2=\E_y\E_{t'}\chi(t')\phi(y)\overline{\phi(y+t')}$. For fixed $y,t'$,
$\phi(y)\overline{\phi(y+t')}=V(x+a)\overline{V(x)}$ with $V=\vd g{y}{t'}$, and \eqref{eq:shift} on $A$
with the shift $a$ gives $\E_xV(x+a)\overline{V(x)}=\sum_\xi\abs{\fc V(\xi)}^2\xi(a)$. Averaging
over $x$ and interchanging the averages gives the identity. Averaging it over $a'\in A$, the
orthogonality relation $\E_{a'}\xi(a')=\ind{\xi=0}$ and $\fc V(0)=\E_xV(x)$ give
$\E_{a'}\fw g{a'}\chi=\E_y\E_{t'}\chi(t')\abs{\E_x\vd g{y}{t'}(x)}^2$. This real number is at most
its modulus, which is at most $\Re\boxa g$ by $\abs{\chi(t')}=1$ and (b).

(e) Put $c(y,y')=\E_xg(x,y)\overline{g(x,y')}$, so that $\E_x\vd g{y}{t'}(x)=c(y,y+t')$. By (b) and
the translation $y'=y+t'$,
\[
\boxa g=\E_{y,y'}c(y,y')\overline{c(y,y')}
=\E_{y'\in B}\E_{x'\in A}\E_{y\in B}\E_{x\in A}\,g(x,y)\,\overline{g(x,y')}\,
\overline{g(x',y)}\,g(x',y').
\]
Now $\Re\boxa g\le\abs{\boxa g}$, and since an average over a nonempty set is at most its largest
term in modulus, there are $y'\in B$ and $x'\in A$ with
$\abs{\boxa g}\le\abs{\E_{y}\E_{x}g(x,y)\overline{g(x,y')}\,\overline{g(x',y)}g(x',y')}$. Take
$u(x)=\overline{g(x,y')}$ and $v(y)=\overline{g(x',y)}g(x',y')$, which are bounded. The bound on
$\hd gxa$ holds since $g$ is bounded. By Parseval's identity
$\sum_\psi\abs{\fc\phi(\psi)}^2=\E_y\abs{\phi(y)}^2$, so
$\sum_\psi\fw ga\psi=\E_x\E_y\abs{\hd gxa(y)}^2\le1$, and in the same way
$\sum_\xi\pw t\xi=\E_y\E_x\abs{\vd gyt(x)}^2\le1$.
\end{proof}

Given a character $\beta(a)\in\dualg B$ for every $a$ in a subset $H$ of $A$, the sum of the weights
$\fw ga{\beta(a)}$ over $H$ is controlled by a fourth moment of the exponential sums
\[
\Theta(t,\xi)=\sum_{a\in H}\beta(a)(t)\,\xi(a)\qquad(t\in B,\ \xi\in\dualg A),
\]
and this fourth moment counts the additive quadruples of the graph of $\beta$ on $H$, that is, the
graph energy $\gE H\beta$ introduced in \cref{prop:fibre}, for the group $\dualg B$ in place of
$\Gamma$. The passage from large Fourier coefficients of derivatives to additive quadruples follows
\cite[Proposition~5.1, pp.~19--20]{GreenTaoU3}; here the derivatives in the directions of $B$, which
are functions on $A$, are expanded in the characters of $A$, and those in the directions of $A$ in the
characters of $B$.

\begin{lemma}\label{lem:fourth-moment}
Let $A$ and $B$ be finite abelian groups, $H\subseteq A$ and $\beta\colon A\to\dualg B$.
\begin{enumerate}[label=(\alph*)]
\item $\displaystyle\E_{t\in B}\sum_{\xi\in\dualg A}\abs{\Theta(t,\xi)}^4=\card A\cdot\gE H\beta$.
\item For every $g\colon A\times B\to\C$,
$\displaystyle\sum_{a\in H}\fw ga{\beta(a)}=\E_{t\in B}\sum_{\xi\in\dualg A}\pw t\xi\,\Theta(t,\xi)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Multiplying out $\abs\Theta^4=\Theta\overline\Theta\cdot\overline\Theta\Theta$ gives a sum over
$(a,b,c,d)\in H^4$ of
\[
\beta(a)(t)\xi(a)\cdot\overline{\beta(b)(t)\xi(b)}\cdot\overline{\beta(c)(t)\xi(c)}\cdot\beta(d)(t)\xi(d)
=\bigl(\beta(a)-\beta(b)-\beta(c)+\beta(d)\bigr)(t)\cdot\xi(a-b-c+d),
\]
since characters are homomorphisms into the multiplicative group and $\overline{\psi(t)}=(-\psi)(t)$.
By the orthogonality relations, the average over $t$ of the first factor is the indicator of
$\beta(a)-\beta(b)=\beta(c)-\beta(d)$, and the sum over $\xi$ of the second factor is $\card A$ times
the indicator of $a-b=c-d$. Interchanging the sums gives $\card A$ times the number of quadruples with
both properties, which is $\card A\cdot\gE H\beta$.

(b) Insert \cref{lem:box}(d) for each $a\in H$, interchange the finite sums over $a$ and $\xi$ with
each other and with the averages over $y$ and $t$, and collect the average over $y$ on the factor
$\abs{\fc{\vd gyt}(\xi)}^2$, which does not depend on $a$.
\end{proof}

\subsection{A power bound for rectangles}\label{sec:twofactor-power}

We now bound $\Re\boxa g$ from below by a power of $\boxm g$. For every $a$ we choose a character
$\beta(a)$ of largest weight; \cref{lem:fourth-moment} turns a large mean square into a large graph
energy of $\beta$ on a set $H$ of large weights, \cref{prop:fibre} produces a single character
$\gamma$ taken by $\beta$ on a large part of $H$, and \cref{lem:box}(d) bounds the total weight of
$\gamma$ by $\Re\boxa g$. The hypothesis on $\Gamma$ in \cref{prop:fibre} is supplied by the first
part of the next lemma.

\begin{lemma}\label{lem:concentration}
Let $A$ and $B$ be finite abelian groups and $m\in\N$, and suppose that $b\mapsto mb$ is injective on
$B$.
\begin{enumerate}[label=(\alph*)]
\item If $\gamma\in\dualg B$ and $m\gamma=0$, then $\gamma=0$.
\item If $ma=0$ for every $a\in A$ and $g\colon A\times B\to\C$ is bounded, then
\[
\Bigl(\frac12\Bigr)^{64\dm m+8}\boxm g^{\km m}\le\Re\boxa g .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) An injective map of the finite set $B$ into itself is surjective. For $b\in B$ choose $b'$ with
$b=mb'$; then $\gamma(b)=\gamma(b')^m=(m\gamma)(b')=1$.

(b) Write $\rho=\boxm g$, $d=\dm m$ and $k=\km m=40d+5$. As an average of squares, $\rho\ge0$. If
$\rho=0$, the left side is $0$ because $k\ge1$, and $\Re\boxa g\ge0$ by \cref{lem:box}(b). Let
$\rho>0$ and put $N=\card A$.

For every $a\in A$ choose $\beta(a)\in\dualg B$ with $\fw ga\psi\le\fw ga{\beta(a)}$ for all
$\psi\in\dualg B$. By \cref{lem:box}(c) and (e),
$\E_t\abs{\boxc gat}^2=\sum_\psi\fw ga\psi^2\le\fw ga{\beta(a)}\sum_\psi\fw ga\psi\le\fw ga{\beta(a)}$,
and averaging over $a$ gives $N\rho\le\sum_{a\in A}\fw ga{\beta(a)}$. Let
$H=\{a\in A:\rho/2\le\fw ga{\beta(a)}\}$. The terms with $a\notin H$ contribute less than
$N\rho/2$, so $N\rho/2\le\sum_{a\in H}\fw ga{\beta(a)}$.

Taking real parts in \cref{lem:fourth-moment}(b), whose left side is real, and using the triangle
inequality and $\pw t\xi\ge0$, we get
$\sum_{a\in H}\fw ga{\beta(a)}\le\E_t\sum_\xi\pw t\xi\abs{\Theta(t,\xi)}$. For each $t$ the weights
$\pw t\xi$ are nonnegative with $\sum_\xi\pw t\xi\le1$ by \cref{lem:box}(e), in particular
$\pw t\xi\le1$, so the Cauchy--Schwarz inequality, applied twice, gives
$(\sum_\xi\pw t\xi\abs{\Theta(t,\xi)})^4\le\sum_\xi\pw t\xi\abs{\Theta(t,\xi)}^4
\le\sum_\xi\abs{\Theta(t,\xi)}^4$. All quantities are nonnegative, so by the power-mean inequality
for the average over $t$ and \cref{lem:fourth-moment}(a),
\[
\Bigl(\frac{N\rho}2\Bigr)^4\le\E_{t}\Bigl(\sum_\xi\pw t\xi\abs{\Theta(t,\xi)}\Bigr)^4
\le\E_t\sum_\xi\abs{\Theta(t,\xi)}^4=N\gE H\beta .
\]
Put $\eta=(\rho/2)^4>0$. Then $\eta N^3\le\gE H\beta$, and \cref{prop:fibre}, applied to $A$,
$\Gamma=\dualg B$, $m$, $H$, $\beta$, $N$ and $\eta$, with the hypothesis on $\Gamma$ given by (a) and
$\card H\le N$, gives $\gamma\in\dualg B$ such that at least $\frac\eta8(\eta^{10}/2^{24})^dN$ elements
$a\in H$ have $\beta(a)=\gamma$. Each of them has $\fw ga\gamma\ge\rho/2$, and all weights are
nonnegative, so that
$\frac\eta8(\eta^{10}/2^{24})^d\frac\rho2N\le\sum_{a\in A}\fw ga\gamma$. Dividing by $N$ and applying
\cref{lem:box}(d) gives
\[
\Re\boxa g\ge\frac\eta8\Bigl(\frac{\eta^{10}}{2^{24}}\Bigr)^{d}\frac\rho2
=\frac{\rho^4}{2^7}\cdot\frac{\rho^{40d}}{2^{64d}}\cdot\frac\rho2
=\Bigl(\frac12\Bigr)^{64d+8}\rho^{40d+5}.\qedhere
\]
\end{proof}

The constant $(1/2)^{64\dm m+8}$ is removed by tensor powers. For $N\in\N$ let $A^N$ and $B^N$ be
the groups of tuples indexed by $\nset N$ with coordinatewise addition, and let the \emph{tensor
power} $\tp gN\colon A^N\times B^N\to\C$ be $\tp gN(x,y)=\prod_{k\in\nset N}g(x_k,y_k)$. The
multiplicative derivative of a function $(x,y)\mapsto\prod_kG_k(x_k,y_k)$ in a direction $c$ is
$(x,y)\mapsto\prod_k\md{(c_{1,k},c_{2,k})}G_k(x_k,y_k)$, since conjugation commutes with finite
products, and the average over $A^N\times B^N$ of such a product is the product of the averages over
$A\times B$, by Fubini over the coordinates. Applied twice, this gives
$\boxc{\tp gN}at=\prod_k\boxc g{a_k}{t_k}$, and averaging once more,
$\boxa{\tp gN}=\boxa g^N$ and $\boxm{\tp gN}=\boxm g^N$. Now let $m\in\N$ be such that $mA=0$ and
$b\mapsto mb$ is injective on $B$, and let $g$ be bounded. The groups $A^N$ and $B^N$ satisfy the
same hypotheses, coordinatewise, and $\tp gN$ is bounded. With $c=(1/2)^{64\dm m+8}$ and $k=\km m$,
\cref{lem:concentration}(b) for $\tp gN$ and \cref{lem:box}(b) give
$c\,(\boxm g^k)^N\le\Re(\boxa g^N)=(\Re\boxa g)^N$ for every $N$. If $\boxm g^k$ were larger than
$\Re\boxa g\ge0$, then $(\Re\boxa g/\boxm g^k)^N<c$ for large $N$, which is false. Therefore
\begin{equation}\label{eq:tensor-power}
\boxm g^{\km m}\le\Re\boxa g\qquad\text{for every bounded }g\colon A\times B\to\C,\text{ if }mA=0
\text{ and }b\mapsto mb\text{ is injective on }B.
\end{equation}

\subsection{Descent to the two-factor theorem}\label{sec:twofactor-descent}

It remains to bound $\Re\ga sg$ by a power of $\Re\boxa g$. Restricting one direction of the cube
to the subgroup $A\times\{0\}$ and another to $\{0\}\times B$ can only increase the real part of a
Gowers average; this compares $\ga{r+2}g$ with averages $\bd rg$ whose first two cases are $\boxa g$
and $\boxm g$, and \eqref{eq:tensor-power}, applied to derivatives of $g$, lowers the index of
$\bd rg$ step by step.

\begin{proposition}\label{prop:descent}
Let $A$ and $B$ be finite abelian groups and $g\colon A\times B\to\C$, and for $r\in\N$ put
\[
\bd rg=\E_{a\in A}\E_{t\in B}\ga r{\md{(0,t)}\md{(a,0)}g}.
\]
\begin{enumerate}[label=(\alph*)]
\item $\bd0g=\boxa g$, $\bd1g=\boxm g$, and $\bd{r+1}g=\E_{h\in A\times B}\bd r{\md hg}$ for every
$r\in\N$.
\item For every $r\in\N$, $\bd rg=\Re\bd rg$ and $\Re\bd rg\ge0$.
\item For every $r\in\N$, $\Re\ga{r+2}g\le\Re\bd rg$.
\item Let $m\in\N$ be such that $ma=0$ for every $a\in A$ and $b\mapsto mb$ is injective on $B$, and
let $r\in\N$. Then every bounded $g'\colon A\times B\to\C$ satisfies $(\Re\bd{r+1}{g'})^{\km m}\le\Re\bd r{g'}$
and $(\Re\bd r{g'})^{\km m^r}\le\Re\boxa{g'}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By \cref{lem:cube}(b), $\ga0\phi=\E_z\phi(z)$ and $\ga1\phi=\abs{\E_z\phi(z)}^2$, which gives
$\bd0g=\boxa g$ and $\bd1g=\boxm g$. By \cref{lem:cube}(a), $\ga{r+1}\phi=\E_h\ga r{\md h\phi}$, and
$\md h$ commutes with $\md{(0,t)}$ and $\md{(a,0)}$; moving the average over $h$ outside gives the
recursion.

(b) By induction on $r$, for all $g$ simultaneously: the case $r=0$ is \cref{lem:box}(b), and by (a)
$\bd{r+1}g$ is an average of the real nonnegative numbers $\bd r{\md hg}$.

(c) First let $G$ and $H$ be finite abelian groups, $\iota\colon H\to G$ a homomorphism and
$\Phi\colon G\to\C$. We claim that
\[
\Re\E_{h\in G}\E_{x\in G}\Phi(x)\overline{\Phi(x+h)}\le\Re\E_{a\in H}\E_{x\in G}\Phi(x)\overline{\Phi(x+\iota(a))}.
\]
Put $c(x)=\E_{a\in H}\Phi(x+\iota(a))$; by translation invariance $c(x+\iota(a))=c(x)$. The left side
is $\abs{\E_x\Phi(x)}^2$. The right side is $\Re\E_x\Phi(x)\overline{c(x)}$, and by the invariance of
$c$ and the translation $x\mapsto x+\iota(a)$,
$\E_xc(x)\overline{c(x)}=\E_a\E_x\Phi(x+\iota(a))\overline{c(x+\iota(a))}=\E_x\Phi(x)\overline{c(x)}$;
so the right side is $\E_x\abs{c(x)}^2$. In the same way $\E_xc(x)=\E_x\Phi(x)$, and the claim is
$\abs{\E_xc(x)}^2\le\E_x\abs{c(x)}^2$, which holds by Cauchy--Schwarz. By \cref{lem:cube}(a),
$\ga{r+1}f=\E_{h\in G}\ga r{\md hf}$ and
$\ga r{\md{a'}f}=\E_{h'\in G^r}\E_{x\in G}\cp fx{h'}\,\overline{\cp f{x+a'}{h'}}$ for $f\colon G\to\C$
and $a'\in G$. Applying the claim to $\Phi=\cp f{\cdot}{h'}$ for each $h'$ and averaging over $h'$
gives $\Re\ga{r+1}f\le\Re\E_{a\in H}\ga r{\md{\iota(a)}f}$. We use this first with $G=A\times B$,
$\iota(a)=(a,0)$ and the index $r+1$, and then, for each $a$, with $\iota(t)=(0,t)$, the index $r$ and
the function $\md{(a,0)}g$:
\[
\Re\ga{r+2}g\le\E_{a}\Re\ga{r+1}{\md{(a,0)}g}\le\E_a\E_t\Re\ga r{\md{(0,t)}\md{(a,0)}g}=\Re\bd rg.
\]

(d) The first inequality is proved by induction on $r$, for all bounded $g'$ simultaneously. For
$r=0$ it is \eqref{eq:tensor-power}, by (a). For the step, $\Re\bd{r+2}{g'}=\E_h\Re\bd{r+1}{\md h{g'}}$ and
$\Re\bd{r+1}{g'}=\E_h\Re\bd r{\md h{g'}}$ by (a); the numbers $\Re\bd{r+1}{\md h{g'}}$ are nonnegative by (b),
so the power-mean inequality gives
$(\Re\bd{r+2}{g'})^{\km m}\le\E_h(\Re\bd{r+1}{\md h{g'}})^{\km m}$, and the induction hypothesis applies to
each $\md h{g'}$, which is bounded by \cref{lem:cube}(a). The second inequality follows by induction on
$r$: for $r=0$ it is (a), and
$(\Re\bd{r+1}{g'})^{\km m^{r+1}}=((\Re\bd{r+1}{g'})^{\km m})^{\km m^r}\le(\Re\bd r{g'})^{\km m^r}\le\Re\boxa{g'}$,
where raising the first inequality to the power $\km m^r$ is allowed by (b).
\end{proof}

Together with \cref{lem:box}(e), the descent gives a product correlation in terms of the Gowers
average itself.

\begin{lemma}\label{lem:cut}
Let $A$ and $B$ be finite abelian groups and $m\in\N$ such that $ma=0$ for every $a\in A$ and
$b\mapsto mb$ is injective on $B$, let $s\in\N$ with $s\ge2$, and let $g\colon A\times B\to\C$ be
bounded. Then there are bounded functions $u\colon A\to\C$ and $v\colon B\to\C$ with
\[
(\Re\ga sg)^{\km m^{s-2}}\le\Bigl\lvert\E_{z\in A\times B}g(z)u(z_1)v(z_2)\Bigr\rvert .
\]
\end{lemma}

\begin{proof}
Write $s=r+2$. By \cref{lem:box}(e) there are bounded $u$ and $v$ with
$\Re\boxa g\le\abs{\E_zg(z)u(z_1)v(z_2)}$. By \cref{lem:cube}(c), $\Re\ga sg\ge0$, and
\cref{prop:descent}(c) gives $\Re\ga sg\le\Re\bd rg$. As $x\mapsto x^{\km m^r}$ is increasing on
$[0,\infty)$, \cref{prop:descent}(d) gives
$(\Re\ga sg)^{\km m^r}\le(\Re\bd rg)^{\km m^r}\le\Re\boxa g$.
\end{proof}

\begin{proof}[Proof of \cref{thm:two-factor}]
Let $s$, $m$, $A$, $B$, $f$ and $\delta$ be as in \cref{thm:two-factor}, and write $q=2^s$ and
$k=\km m$. By \cref{lem:cut}, applied to $g=f$, there are bounded $u$ and $v$ with
$(\Re\ga sf)^{k^{s-2}}\le\abs{\E_zf(z)u(z_1)v(z_2)}$. By \cref{lem:cube}(d), $\delta^q\le\abs{\ga sf}$,
and by \cref{lem:cube}(c), $\abs{\ga sf}=\Re\ga sf\le1$. Since $x\mapsto x^{k^{s-2}}$ is increasing on
$[0,\infty)$,
\[
\delta^{qk^{s-2}}=(\delta^q)^{k^{s-2}}\le(\Re\ga sf)^{k^{s-2}}
\le\Bigl\lvert\E_{z\in A\times B}f(z)u(z_1)v(z_2)\Bigr\rvert .
\]
Moreover $0<\delta^q\le1$ and $k\le\Kx m$ by \cref{lem:exponents}, so that
$\delta^{q\Kx m^{s-2}}\le\delta^{qk^{s-2}}$, and the same $u$ and $v$ satisfy the bound with $\Kx m$.
\end{proof}

The descent also bounds the rectangle mean $\boxa f$ itself, which by \cref{lem:box}(a) is the average
of $f(x,y)\overline{f(x+a,y)}\,\overline{f(x,y+t)}f(x+a,y+t)$ over $x,a\in A$ and $y,t\in B$, the
fourth power of the four-cycle norm of \cite[p.~4]{CGSBounded}.

\begin{corollary}\label{cor:four-cycle}
Let $s,m\in\N$ with $s\ge2$, let $A$ and $B$ be finite abelian groups with $mA=0$ such that
$b\mapsto mb$ is injective on $B$, let $f\colon A\times B\to\C$ be bounded and let $\delta$ be a real
number with $0<\delta<\unorm fs$. Then
\[
\delta^{2^s\Kx m^{s-2}}<\Re\boxa f\qquad\text{and}\qquad\delta^{2^s\Kx m^{s-2}}<(\Re\boxa f)^{1/4}.
\]
\end{corollary}

\begin{proof}
Write $s=r+2$ and $q=2^s$. By \cref{lem:cube}(d) applied with the threshold $\unorm fs>0$, and by
\cref{lem:cube}(c), $\delta^q<\unorm fs^q\le\abs{\ga sf}=\Re\ga sf\le1$. By
\cref{prop:descent}(c),(d) and $\Re\ga sf\ge0$,
$(\Re\ga sf)^{\km m^r}\le(\Re\bd rf)^{\km m^r}\le\Re\boxa f$. Since $\km m\le\Kx m$
(\cref{lem:exponents}) and $0<\delta^q\le1$,
\[
\delta^{q\Kx m^r}=(\delta^q)^{\Kx m^r}\le(\delta^q)^{\km m^r}<(\Re\ga sf)^{\km m^r}\le\Re\boxa f .
\]
Put $X=\delta^{q\Kx m^r}$. Then $0<X\le1$, so $X\le X^{1/4}<(\Re\boxa f)^{1/4}$.
\end{proof}

\section{The obstruction for consecutive moduli}\label{sec:obstruction}

This section proves \cref{thm:consecutive} and the bounds for admissible exponents stated after it.
The function of the theorem is the function $\phi_m$ below. As $b$ runs through $\Zm{(m+1)}$, the
function $a\mapsto\phi_m(a,b)$ runs through the functions $a\mapsto\exp(2\pi i\val(a)j/m)$,
$0\le j<m$, taking $j=0$ twice and every other $j$ once; a Fourier expansion in the first coordinate
(\cref{lem:columns}) therefore bounds every correlation of $\phi_m$ with a product $u(a)v(b)$ of
bounded functions by $\sqrt{m+3}/(m+1)$. The lower bound $1/2$ for the norm (\cref{lem:third-norm})
comes from the observation that a two-dimensional cube product of $\phi_m$ is a constant phase as
long as no carry occurs in the second coordinate. The proofs close the section, followed by a
remark on the point mass.

Throughout, for $n\ge1$ and $k\in\N$ we write $[k]_n\in\Zm n$ for the residue class of $k$; thus
$[\val(j)]_n=j$ for $j\in\Zm n$, $\val([k]_n)=k$ if $k<n$, and $k\mapsto[k]_n$ is additive and
multiplicative. For $m\ge1$ let
\[
\chi_m\colon\Zm m\to\C,\qquad \chi_m(j)=\exp\bigl(2\pi i\val(j)/m\bigr)
\]
be the standard additive character of $\Zm m$. It takes values of modulus one, satisfies
$\chi_m(0)=1$, $\chi_m(j+j')=\chi_m(j)\chi_m(j')$, $\chi_m(-j)=\overline{\chi_m(j)}$ and
$\chi_m([k]_m)=\exp(2\pi ik/m)$ for $k\in\N$, and it is primitive, which gives, for every
$d\in\Zm m$,
\[
\sum_{a\in\Zm m}\chi_m(ad)=\begin{cases}m,&d=0,\\0,&d\ne0.\end{cases}
\]
Finally put
\[
\phi_m\colon\Zm m\times\Zm{(m+1)}\to\C,\qquad \phi_m(a,b)=\chi_m\bigl(a\,[\val(b)]_m\bigr).
\]
When $m$ is fixed we write $\chi$ and $\phi$, and $G=\Zm m\times\Zm{(m+1)}$.

\begin{lemma}\label{lem:columns}
Let $m\ge1$. For every $u\colon\Zm m\to\C$,
\[
\sum_{j\in\Zm m}\Bigl\lvert\E_{a\in\Zm m}u(a)\chi_m(aj)\Bigr\rvert^2=\E_{a\in\Zm m}\abs{u(a)}^2 .
\]
\end{lemma}

\begin{proof}
Expand $\abs z^2=z\overline z$; conjugation commutes with averages and
$\chi(aj)\overline{\chi(bj)}=\chi(j(a-b))$, so the left-hand side is
$\E_a\E_b\,u(a)\overline{u(b)}\sum_j\chi(j(a-b))$. By primitivity the inner sum is
$m\,\ind{a=b}$, and the average over $b$ leaves $u(a)\overline{u(a)}=\abs{u(a)}^2$.
\end{proof}

For $x\in G$ and $h=(h_0,h_1)\in G^2$ we write $x=(x_1,x_2)$ and $h_i=(h_{i,1},h_{i,2})$ with first
coordinates in $\Zm m$ and second coordinates in $\Zm{(m+1)}$.

\begin{lemma}\label{lem:third-norm}
Let $m\ge1$. Then $(1/2)^{2^3}\le\abs{\ga3{\phi_m}}$, and $1/2\le\unorm{\phi_m}s$ for every
$s\in\N$ with $s\ge3$.
\end{lemma}

\begin{proof}
Step 1 (no carry). For $g\colon G\to\C$, $x\in G$ and $h\in G^2$ the cube product of
\cref{def:cube} is
$\cp gxh=g(x)\,\overline{g(x+h_1)}\,\overline{g(x+h_0)}\,g\bigl(x+(h_0+h_1)\bigr)$, since the vertices
of $\cube2$ of weight $1$ carry the shifts $h_0$ and $h_1$ and the vertex of weight $2$ carries
$h_0+h_1$. Let $x\in G$ and $h\in G^2$ satisfy $\val(x_2)+\val(h_{0,2})+\val(h_{1,2})<m+1$. Write
$b=x_2$ and $r_i=h_{i,2}$. Every partial sum of $\val(b),\val(r_0),\val(r_1)$ is less than $m+1$, so
no reduction modulo $m+1$ occurs:
\[
\val(r_0+r_1)=\val(r_0)+\val(r_1),\quad \val(b+r_i)=\val(b)+\val(r_i),\quad
\val\bigl(b+(r_0+r_1)\bigr)=\val(b)+\val(r_0)+\val(r_1).
\]
Put $\beta=[\val(b)]_m$, $\rho_i=[\val(r_i)]_m$, $a=x_1$ and $c_i=h_{i,1}$. By the additivity of
$[\cdot]_m$ and of $\chi$ and by $\chi(-y)=\overline{\chi(y)}$, the cube product $\cp\phi xh$
equals $\chi(E)$ with
\[
E=a\beta-(a+c_1)(\beta+\rho_1)-(a+c_0)(\beta+\rho_0)+(a+c_0+c_1)(\beta+\rho_0+\rho_1)
=c_0\rho_1+c_1\rho_0,
\]
the other terms cancelling in the commutative ring $\Zm m$. Thus
$\cp\phi xh=\chi\bigl(h_{0,1}[\val(h_{1,2})]_m+h_{1,1}[\val(h_{0,2})]_m\bigr)$.

Step 2 (counting). Let $k\le m+1$. The residues $[j]_{m+1}$ with $j<k$ are $k$ distinct elements $b$
of $\Zm{(m+1)}$ with $\val(b)=j$. For $K\in\N$ with $4K<m+1$, taking $k=m+1-K$ shows that at least
$m+1-K$ elements $b$ satisfy $\val(b)+K<m+1$, and $4(m+1-K)\ge3(m+1)$. Taking
$k=\fl{(m+8)/8}$, for which $8j\le8k-8\le m$ whenever $j<k$, shows that at least $k$ elements $b$
satisfy $8\val(b)<m+1$, and $8k\ge m+1$.

Step 3 (one pair of directions). Let $h\in G^2$ with $8\val(h_{0,2})<m+1$ and $8\val(h_{1,2})<m+1$.
Put $\gamma=\chi(h_{0,1}[\val(h_{1,2})]_m+h_{1,1}[\val(h_{0,2})]_m)$, a number of modulus one, and
$K=\val(h_{0,2})+\val(h_{1,2})$, so that $4K<m+1$. For $x\in G$ let $\iota(x)=1$ if
$\val(x_2)+K<m+1$ and $\iota(x)=0$ otherwise. Then
$2\iota(x)-1\le\Re\bigl(\overline\gamma\,\cp\phi xh\bigr)$: if $\iota(x)=1$, then $\cp\phi xh=\gamma$ by
Step 1, and if $\iota(x)=0$, then $\abs{\cp\phi xh}\le1$ by \cref{lem:cube}(c), so the real part is
at least $-1$. The function $2\iota-1$ depends only on $x_2$, so its average over $G$ is its average
over $\Zm{(m+1)}$, which is at least $2\cdot\frac34-1=\frac12$ by Step 2. Averaging over $x$,
\[
\frac12\le\Re\Bigl(\overline\gamma\,\E_x\cp\phi xh\Bigr)\le\Bigl\lvert\E_x\cp\phi xh\Bigr\rvert .
\]

Step 4 (the average of order three). By \cref{lem:cube}(b), $\ga3\phi$ is the nonnegative real
number $\E_{h\in G^2}\abs{\E_{x\in G}\cp\phi xh}^2$. For $b\in\Zm{(m+1)}$ let $\tau(b)=1$ if
$8\val(b)<m+1$ and $\tau(b)=0$ otherwise. By Step 3,
$\frac14\,\tau(h_{0,2})\tau(h_{1,2})\le\abs{\E_x\cp\phi xh}^2$ for every $h\in G^2$. By Step 2 the
average of $g\mapsto\tau(g_2)$ over $G$ is at least $1/8$, and by Fubini the average of
$\tau(h_{0,2})\tau(h_{1,2})$ over $h\in G^2=G\times G$ is the square of this average. Hence
\[
\Bigl(\frac12\Bigr)^{2^3}=\frac14\Bigl(\frac18\Bigr)^2\le
\E_h\tfrac14\,\tau(h_{0,2})\tau(h_{1,2})\le\E_h\Bigl\lvert\E_x\cp\phi xh\Bigr\rvert^2=\abs{\ga3\phi}.
\]
Finally, \cref{lem:cube}(e), applied with the orders $3\le s$ and the number $1/2\ge0$, turns this
bound into $1/2\le\unorm\phi s$.
\end{proof}

\begin{proof}[Proof of \cref{thm:consecutive}]
Let $m\ge1$ and let $f$ be as in the theorem. For $z\in G$, since $\chi([k]_m)=\exp(2\pi ik/m)$ for
$k\in\N$ and $[\val(z_1)\val(z_2)]_m=z_1[\val(z_2)]_m$, we have $f(z)=\chi(z_1[\val(z_2)]_m)$; so
$f=\phi$.

(a) The values of $\chi$ have modulus one.

(b) Let $u\colon\Zm m\to\C$ and $v\colon\Zm{(m+1)}\to\C$ be bounded, and put
$U(j)=\E_{a\in\Zm m}u(a)\chi(aj)$ for $j\in\Zm m$. Averaging first over $a$ (Fubini) and using the
triangle inequality and $\abs v\le1$,
\[
\Bigl\lvert\E_zf(z)u(z_1)v(z_2)\Bigr\rvert=\Bigl\lvert\E_{b}v(b)\,U\bigl([\val(b)]_m\bigr)\Bigr\rvert
\le\frac1{m+1}\sum_{b\in\Zm{(m+1)}}\Bigl\lvert U\bigl([\val(b)]_m\bigr)\Bigr\rvert .
\]
As $b$ runs through $\Zm{(m+1)}$, $\val(b)$ runs once through $0,\dots,m$; the classes $[k]_m$ with
$k<m$ run once through $\Zm m$, and $[m]_m=0$. Hence the sum on the right is $\sum_{j\in\Zm m}w_j\abs{U(j)}$
with $w_0=2$ and $w_j=1$ for $j\ne0$. By the Cauchy--Schwarz inequality, $\sum_jw_j^2=m+3$ and
$\sum_j\abs{U(j)}^2=\E_a\abs{u(a)}^2\le1$ (\cref{lem:columns}), this sum is at most $\sqrt{m+3}$,
which gives the bound $\sqrt{m+3}/(m+1)$. Moreover $(m+3)/(m+1)^2\le2/(m+1)$, since $m+3\le2m+2$
for $m\ge1$, so the correlation is also at most $\sqrt{2/(m+1)}$.

(c) This is \cref{lem:third-norm}.

(d) Let $s\ge3$ and let $C$ satisfy the hypothesis. The function $f$ is bounded by (a) and has
$\unorm fs\ge1/2$ by (c), so the hypothesis gives bounded $u,v$ with
$(1/2)^C\le\abs{\E_zf(z)u(z_1)v(z_2)}$, and by (b)
\[
0<(1/2)^C\le\frac{\sqrt{m+3}}{m+1}\le\sqrt{2/(m+1)} .
\]
Taking logarithms to base $2$ gives $-C\le-\log_2\bigl((m+1)/\sqrt{m+3}\bigr)$ and
$-C\le\frac12\log_2(2/(m+1))=-\frac12\log_2((m+1)/2)$, which are the two inequalities of (d).
\end{proof}

\begin{proof}[Proof of the bounds for admissible exponents stated after \cref{thm:consecutive}]
Let $s\ge2$ and $m\ge2$, and let $A$, $B$, a bounded $f$ on $A\times B$ and $\delta$ be as in
\cref{thm:two-factor}. Since $2^{\nlog m}\le m$, we have $\nlog m\le\log_2m$, and $1\le\log_2m$;
hence $\Kx m\le240(1+\nlog m)\le480\log_2m$. By \cref{thm:two-factor} there are bounded $u,v$ with
$\delta^{q\Kx m^{s-2}}\le\abs{\E_zf(z)u(z_1)v(z_2)}$, where the natural power equals the real power.
Since $\delta\le\unorm fs\le1$ by \cref{lem:cube}(c) and $q\Kx m^{s-2}\le2^s(480\log_2m)^{s-2}$, the
real power $\delta^{2^s(480\log_2m)^{s-2}}$ is at most $\delta^{q\Kx m^{s-2}}$, so
$2^s(480\log_2m)^{s-2}$ is admissible for $(s,m)$. In the same way the first bound of
\cref{thm:two-factor} shows that $8\km m$ is admissible for $(3,m)$, and $8\km m=320\dm m+40$. If
$m\ge32$, then $5\le\nlog m\le\log_2m$ and $\dm m\le3+6\log_2m$, so
$8\km m\le1000+1920\log_2m\le2120\log_2m$. If $2\le m\le31$, then $\dm m\le m+1$, and
$8\km m\le320m+360\le2120\log_2m$, because $2120\log_2x-320x-360$ is concave in $x>0$ and positive
at $x=2$ and at $x=31$.

Now let $s\ge3$, $m\ge1$ and let $C$ be admissible for $(s,m)$. The groups $\Zm m$ and $\Zm{(m+1)}$
satisfy the hypotheses of \cref{thm:two-factor}, as noted before \cref{thm:consecutive}. Applying
admissibility to these groups and to $\delta=1/2$ gives the hypothesis of \cref{thm:consecutive}(d),
so $\log_2((m+1)/\sqrt{m+3})\le C$ and $\frac12\log_2((m+1)/2)\le C$. Let $m\ge2$ and
$a=\log_2(3/2)$. Since $(3/2)^3\le2^2$, we have $0\le a\le2/3$, and for $t=m/2\ge1$ the inequality
$t^a\le1+a(t-1)$ of Bernoulli gives
$m^a=\frac32t^a\le\frac32+\frac32a(t-1)\le t+\frac12=\frac{m+1}2$. Hence
$a\log_2m\le\log_2((m+1)/2)\le2C$.
\end{proof}

\begin{remark}\label{rem:point-mass}
Every exponent that is valid at all thresholds on a fixed group with more than one element is at
least $2^s/(s+1)$. Precisely: (a) let $s\in\N$, let $A$ and $B$ be finite abelian groups such that
$A\times B$ has more than one element, and let $C$ be a real number; if for every bounded
$f\colon A\times B\to\C$ and every real number $\delta$ with $0<\delta\le\unorm fs$ there are bounded
$u\colon A\to\C$ and $v\colon B\to\C$ with $\delta^C\le\abs{\E_zf(z)u(z_1)v(z_2)}$, then
$2^s/(s+1)\le C$; (b) the same holds for $n\in\N$ and a family $(A_i)_{i\in\nset n}$ of finite
abelian groups whose product has more than one element, with products $\prod_iu_i(x_i)$ of bounded
$u_i\colon A_i\to\C$ in place of $u(z_1)v(z_2)$. Indeed, let $\Gamma$ be the group in question,
$N=\card\Gamma\ge2$, and let $\mathbf 1_0$ be the indicator function of $\{0\}$. In the cube product
$\cp{\mathbf 1_0}xh$ the factor at $o$ vanishes unless $x=0$, and for $x=0$ the factor at the
vertex with the single bit $i$ vanishes unless $h_i=0$; so $\ga s{\mathbf 1_0}=N^{-(s+1)}$ and
$\unorm{\mathbf 1_0}s=N^{-(s+1)/2^s}>0$. Every bounded $w$ on $\Gamma$ satisfies
$\abs{\E_x\mathbf 1_0(x)w(x)}=\abs{w(0)}/N\le1/N$. The hypothesis at $\delta=\unorm{\mathbf 1_0}s$
therefore gives $N^{-C(s+1)/2^s}\le1/N$, and since $\log N>0$, $C\ge2^s/(s+1)$.

(c) For $s\ge2$ and $m\ge2$, the infimum of the real numbers admissible for $(s,m)$ is at least
$2^s/(s+1)$: the set is nonempty by the bounds after \cref{thm:consecutive}, and every admissible
$C$ satisfies (a) for $A=\Zm m$ and a group $B$ with one element, since $m$ annihilates $\Zm m$ and
multiplication by $m$ is injective on $B$.

(d) The bound $2^s/(s+1)$ is attained for $m=1$. Let $s\in\N$. Every bounded $g$ on a finite abelian
group $\Gamma$ satisfies $\unorm gs^{2^s}\le(\E_x\abs{g(x)})^{s+1}$: the modulus of $\cp gxh$ is at
most $\abs{g(x)}\prod_{i\in\nset s}\abs{g(x+h_i)}$, since the other factors are bounded, and the
average of this product over $h\in\Gamma^s$ and then over $x$ is $(\E_x\abs{g(x)})^{s+1}$. If $A$ is
a finite abelian group with $1\cdot A=0$, so that $A=\{0\}$, and $B$ is a finite abelian group, then
every $f\colon A\times B\to\C$ has bounded $u$ and $v$ with $\abs{\E_zf(z)u(z_1)v(z_2)}=\E_z\abs{f(z)}$
(take $u=1$ and $v(b)=\overline{f(0,b)}/\abs{f(0,b)}$, with $v(b)=0$ if $f(0,b)=0$). For bounded $f$ and
$0<\delta\le\unorm fs$ this gives $\delta^{2^s}\le(\E_z\abs{f(z)})^{s+1}$, so $2^s/(s+1)$ is
admissible for $(s,1)$, and by (a) with $A=\{0\}$ and $B=\Zm2$ every real number admissible for
$(s,1)$ is at least $2^s/(s+1)$.
\end{remark}

\section{From two factors to many}\label{sec:manyfactor}

This section proves \cref{thm:many-factor}. For $n\in\N$ and a family $(A_i)_{i\in\nset{n+1}}$ of
abelian groups, the \emph{head-tail isomorphism} is
\[
\htail n\colon\prod_{i\in\nset{n+1}}A_i\to A_0\times\prod_{i\in\nset n}A_{i+1},\qquad
\htail n(x)=\bigl(x_0,(x_{i+1})_{i\in\nset n}\bigr);
\]
it is additive because addition is coordinatewise, and its inverse sends $(a,y)$ to the tuple with
entry $a$ at $0$ and entry $y_i$ at $i+1$. By \eqref{eq:iso}, transport along $\htail n$ preserves
averages and the averages $\ga s\cdot$.

The proof has two stages. In the first (\cref{lem:product-tests}), a bounded function $\Phi$ that
satisfies the dual bound \eqref{eq:dual} and has a large pairing with some bounded function is shown
to correlate with a product of functions of the single coordinates. Pairwise coprimality makes
multiplication by the first annihilator injective on the product of the remaining factors, so
\cref{lem:cut} separates the first coordinate and gives a test $u_0$ on $A_0$. Contracting $\Phi$
against $u_0$ gives a function of the remaining coordinates which again satisfies \eqref{eq:dual}:
its pairing with $w$ is the pairing of $\Phi$ with $u_0\otimes w$, and by \eqref{eq:tensor}
$\abs{\ga s{u_0\otimes w}}=\abs{\ga s{u_0}}\abs{\ga sw}\le\abs{\ga sw}$. This is what allows an
induction on the number of factors. In the second stage, applied to the dual functions of
\cref{def:dual}, \cref{lem:product-tests} replaces the vertices of a Gowers inner product one at a
time by products of functions of the single coordinates, and fixing the directions of the cube gives
the theorem. \Cref{lem:pairing-norm,lem:product-tests} are used again in \cref{sec:inverse}.

\begin{lemma}\label{lem:pairing-norm}
Let $G$ be a finite abelian group, $s\in\N$, and let $\Psi\colon G\to\C$ satisfy the dual bound
\eqref{eq:dual} of order $s$. Let $w\colon G\to\C$ be bounded and let $\epsilon\ge0$ be a real number
with $\epsilon\le\abs{\E_xw(x)\Psi(x)}$. Then $\epsilon^2\le\unorm\Psi s$.
\end{lemma}

\begin{proof}
Since $\abs w\le1$, the triangle inequality and the Cauchy--Schwarz inequality give
$\epsilon^2\le(\E_x\abs{\Psi(x)})^2\le\E_x\abs{\Psi(x)}^2$. Testing \eqref{eq:dual} with
$\overline\Psi$, for which $\E_x\overline{\Psi(x)}\Psi(x)=\E_x\abs{\Psi(x)}^2\ge0$, gives
$(\E_x\abs{\Psi(x)}^2)^{2^s}\le\abs{\ga s{\overline\Psi}}=\abs{\ga s\Psi}$ by the conventions of
\cref{sec:defs}. Hence $(\epsilon^2)^{2^s}\le\abs{\ga s\Psi}$, and \cref{lem:cube}(d) gives
$\epsilon^2\le\unorm\Psi s$.
\end{proof}

\begin{lemma}\label{lem:product-tests}
Let $s\in\N$ with $s\ge2$. Let $n\in\N$, let $(A_i)_{i\in\nset n}$ be a family of finite abelian
groups, put $X=\prod_{i\in\nset n}A_i$, and let $(m_i)_{i\in\nset n}$ be a pairwise coprime family
of natural numbers with $m_iA_i=0$ for every $i$. Let $\Phi\colon X\to\C$ be bounded and satisfy
the dual bound \eqref{eq:dual} of order $s$. Let $\psi\colon X\to\C$ be bounded and let $\epsilon$
be a real number with $0\le\epsilon\le\abs{\E_{x\in X}\psi(x)\Phi(x)}$. Then there is a family of
bounded functions $u_i\colon A_i\to\C$, $i\in\nset n$, with
\[
\epsilon^{\Lst}\le\Bigl\lvert\E_{x\in X}\Phi(x)\prod_{i\in\nset n}u_i(x_i)\Bigr\rvert,
\]
where $\Lst$ is the number of \cref{def:exponents} for the family $(m_i)$.
\end{lemma}

\begin{proof}
We fix $s$ and argue by induction on $n$, for all families of groups and of annihilators and all
$\Phi$, $\psi$ and $\epsilon$ at once. For $n=0$ the group $X$ has one element $\ast$, every average
over $X$ is the value at $\ast$, the empty product is $1$ and $\Lst=1$; the claim is
$\epsilon\le\abs{\psi(\ast)\Phi(\ast)}\le\abs{\Phi(\ast)}$.

Assume the statement for families of length $n$ and let $(A_i)_{i\in\nset{n+1}}$,
$(m_i)_{i\in\nset{n+1}}$, $\Phi$, $\psi$ and $\epsilon$ be as in the statement. Put
$Y=\prod_{i\in\nset n}A_{i+1}$, $\sigma=\htail n$ and $\Phi_1=\Phi\circ\sigma^{-1}$ on $A_0\times Y$.
By \eqref{eq:iso}, $\Phi_1$ is bounded and satisfies \eqref{eq:dual}, and
$\E_z\varphi(z)\Phi_1(z)=\E_x\varphi(\sigma(x))\Phi(x)$ for every $\varphi\colon A_0\times Y\to\C$.

The first coordinate. By \cref{lem:pairing-norm}, $\epsilon^2\le\unorm\Phi s$; by
\cref{def:norm}, \eqref{eq:iso} and \cref{lem:cube}(c) with $s\ge1$,
$\epsilon^{2^{s+1}}\le\abs{\ga s\Phi}=\abs{\ga s{\Phi_1}}=\Re\ga s{\Phi_1}$. Multiplication by $m_0$
is injective on $Y$: if $m_0y=0$, every entry $c=y_i\in A_{i+1}$ satisfies $m_0c=0=m_{i+1}c$, and
since $m_0$ and $m_{i+1}$ are coprime, B\'ezout's identity $\alpha m_0+\beta m_{i+1}=1$ with
$\alpha,\beta\in\Z$ gives $c=\alpha m_0c+\beta m_{i+1}c=0$. As $m_0A_0=0$ and $s\ge2$, \cref{lem:cut}
gives bounded $u_0\colon A_0\to\C$ and $v\colon Y\to\C$ with
\[
\epsilon^{2^{s+1}\km{m_0}^{s-2}}\le\bigl(\Re\ga s{\Phi_1}\bigr)^{\km{m_0}^{s-2}}\le\epsilon_1,\qquad
\epsilon_1=\Bigl\lvert\E_{z\in A_0\times Y}\Phi_1(z)u_0(z_1)v(z_2)\Bigr\rvert .
\]

The contraction. Put $\Phi'(y)=\E_{a\in A_0}u_0(a)\Phi_1(a,y)$ for $y\in Y$, a bounded function. For
every $w\colon Y\to\C$, Fubini gives $\E_yw(y)\Phi'(y)=\E_z u_0(z_1)w(z_2)\Phi_1(z)$, so by
\eqref{eq:dual} for $\Phi_1$, \eqref{eq:tensor} and \cref{lem:cube}(c),
\[
\Bigl\lvert\E_yw(y)\Phi'(y)\Bigr\rvert^{2^s}\le\abs{\ga s{u_0\otimes w}}
=\abs{\ga s{u_0}}\,\abs{\ga sw}\le\abs{\ga sw};
\]
thus $\Phi'$ satisfies \eqref{eq:dual}, and $w=v$ gives $\epsilon_1=\abs{\E_yv(y)\Phi'(y)}$.

The induction. The family $(A_{i+1})_{i\in\nset n}$ with the annihilators $(m_{i+1})_{i\in\nset n}$
satisfies the hypotheses, since $i\mapsto i+1$ is injective. The induction hypothesis for $\Phi'$,
$v$ and $\epsilon_1$ gives bounded $u'_i\colon A_{i+1}\to\C$ with
$\epsilon_1^{L'}\le\abs{\E_y\Phi'(y)\prod_{i\in\nset n}u'_i(y_i)}$, where
$L'=\prod_{i\in\nset n}2^{s+1}\km{m_{i+1}}^{s-2}$. Let $u$ be the family with $u_0$ at $0$ and
$u'_i$ at $i+1$. Since $\Lst=2^{s+1}\km{m_0}^{s-2}L'$,
\[
\epsilon^{\Lst}=\bigl(\epsilon^{2^{s+1}\km{m_0}^{s-2}}\bigr)^{L'}\le\epsilon_1^{L'}
\le\Bigl\lvert\E_{y}\Phi'(y)\prod_{i\in\nset n}u'_i(y_i)\Bigr\rvert
=\Bigl\lvert\E_{x\in X}\Phi(x)\prod_{i\in\nset{n+1}}u_i(x_i)\Bigr\rvert,
\]
the last equality by the definition of $\Phi'$, Fubini and the transport along $\sigma$.
\end{proof}

\begin{proof}[Proof of \cref{thm:many-factor}]
Let $n,s,(m_i),(A_i),f$ and $\delta$ be as in the theorem, put $X=\prod_{i\in\nset n}A_i$ and
$\epsilon=\delta^q$. By \cref{lem:cube}(d), $\epsilon\le\abs{\ga sf}$, and $\abs{\ga sf}\le1$ by
\cref{lem:cube}(c); so $0<\epsilon\le1$. For $h\in X^s$, $\omega\in\cube s$ and $i\in\nset n$ we
write $\cs\omega h_i$ for the entry at $i$ of $\cs\omega h\in X$.

Replacing the vertices. For every $S\subseteq\cube s$ with $o\notin S$ there are bounded
$u_{\omega,i}\colon A_i\to\C$, $\omega\in\cube s$, $i\in\nset n$, such that the family $F$ with
$F_\omega(x)=\prod_{i\in\nset n}u_{\omega,i}(x_i)$ for $\omega\in S$ and $F_\omega=f$ for
$\omega\notin S$ satisfies $\epsilon^{\Lst^{\card S}}\le\abs{\gi sF}$.
We prove this by induction on $S$. For $S=\varnothing$ take all $u_{\omega,i}=1$; then $\gi sF=\ga sf$.
Let $S$ satisfy the claim with tests $u$ and family $F$, and let $\nu\in\cube s\setminus S$ with
$\nu\ne o$. Every member of $F$ is bounded. By \cref{lem:dual}(c),(d) with $s\ge1$, the dual
function $\Phi=\dualf\nu F$ is bounded and satisfies \eqref{eq:dual}, and by \cref{lem:dual}(a)
$\abs{\gi sF}=\abs{\E_y\psi(y)\Phi(y)}$ for the bounded function $\psi=\Cj^{\wt\nu}\circ F_\nu$.
\Cref{lem:product-tests} with the threshold $\abs{\gi sF}$ gives bounded $u'_i\colon A_i\to\C$ with
$\abs{\gi sF}^{\Lst}\le\abs{\E_x\Phi(x)\prod_iu'_i(x_i)}$. Replace $u_{\nu,i}$ by the bounded
function $\Cj^{\wt\nu}\circ u'_i$. Since $\Cj^k$ commutes with products and $\Cj^k\Cj^kz=z$, the new
family differs from $F$ only at $\nu$, where it is $\Cj^{\wt\nu}$ of $x\mapsto\prod_iu'_i(x_i)$; by
\cref{lem:dual}(a),(b) its inner product is $\E_y\Phi(y)\prod_iu'_i(y_i)$. Hence
\[
\epsilon^{\Lst^{\card S+1}}=\bigl(\epsilon^{\Lst^{\card S}}\bigr)^{\Lst}\le\abs{\gi sF}^{\Lst}
\le\Bigl\lvert\E_y\Phi(y)\prod_iu'_i(y_i)\Bigr\rvert,
\]
which is the claim for $S\cup\{\nu\}$.

Fixing the directions. Take $S=\cube s\setminus\{o\}$, so that $\card S=q-1$. Exchanging the averages
over $x$ and $h$ and using that an average is at most its largest term in modulus, we find $h\in X^s$
with
\[
\epsilon^{\Lst^{q-1}}\le\abs{\gi sF}\le\Bigl\lvert\E_{x\in X}\cp Fxh\Bigr\rvert .
\]
Put $u_i(a)=\prod_{\omega\in S}\Cj^{\wt\omega}u_{\omega,i}(a+\cs\omega h_i)$ for $i\in\nset n$ and
$a\in A_i$; these functions are bounded. For every $x\in X$, $\cp Fxh=f(x)\prod_iu_i(x_i)$: the factor
at $o$ is $f(x)$, since $\wt o=0$ and $\cs oh=0$, and for $\omega\in S$ the factor is
$\prod_i\Cj^{\wt\omega}u_{\omega,i}(x_i+\cs\omega h_i)$, because addition in $X$ is coordinatewise and
$\Cj^{\wt\omega}$ commutes with products; exchanging the products over $\omega$ and $i$ gives the
claim. Therefore
\[
\delta^{q\Lst^{q-1}}=\epsilon^{\Lst^{q-1}}\le\Bigl\lvert\E_xf(x)\prod_{i\in\nset n}u_i(x_i)\Bigr\rvert .
\]
Finally $\km{m_i}\le\Kx{m_i}$ for every $i$ (\cref{lem:exponents}), so $\Lst\le L$, and since
$0<\epsilon\le1$, $\delta^{qL^{q-1}}=\epsilon^{L^{q-1}}\le\epsilon^{\Lst^{q-1}}$, which gives the bound
with $L$.
\end{proof}

\section{Polynomial phases and the inverse theorem on the product}\label{sec:inverse}

This section proves \cref{thm:inverse} and its consequence \cref{cor:squarefree}. Product correlation
alone does not give the theorem: a product test $u_i$ on $A_i$ is an arbitrary bounded function, and
the inverse theorem of $A_i$ applies only to a function with a large $U^s$ norm on $A_i$. The proof
therefore repeats the induction of the proof of \cref{thm:many-factor} and, after each replacement of
a vertex by a product test, replaces that test by a product of phases $\ee{-P_i(x_i)}$ of polynomials
on the factors (\cref{lem:phase}). Contracting the dual function against the tests on all
coordinates but one gives a function on one factor that satisfies \eqref{eq:dual};
\cref{lem:pairing-norm} turns its large pairing into a large $U^s$ norm, and the inverse theorem of
that factor applies. The loss of one replacement is controlled by the recurrence \eqref{eq:loss},
and at the end all phases collapse into one phase on the product. Throughout, for a family
$A=(A_i)_{i\in\nset n}$ of abelian groups we write $X=\prod_{i\in\nset n}A_i$, and for $y\in X^r$,
$\omega\in\cube r$ and $i\in\nset n$ we write $\cs\omega y_i$ for the coordinate of index $i$ of
$\cs\omega y\in X$.

\subsection{Replacing the coordinate tests by phases}\label{sec:inverse-phases}

The proofs use the following closure properties of the polynomials of \cref{def:polynomial}. Let $G$
and $H$ be abelian groups and $d\in\N$. The constant map $0$ is a polynomial of degree at most $d$;
if $P$ and $Q$ are polynomials of degree at most $d$ on $G$, so are $x\mapsto P(x)+Q(x)$,
$x\mapsto kP(x)$ for $k\in\Z$ and $x\mapsto P(x+t)$ for $t\in G$, and so is every finite sum of such
polynomials; if $\phi\colon H\to G$ is a homomorphism, $P\circ\phi$ is a polynomial of degree at most
$d$ on $H$; and if $Q_i\colon A_i\to\T$ is a polynomial of degree at most $d$ for every
$i\in\nset n$, so is $x\mapsto\sum_iQ_i(x_i)$ on $X$. Indeed, the alternating sum of
\cref{def:polynomial} is additive in $P$ and commutes with the action of an integer on $\T$; that of
$P(\cdot+t)$ at $(x,h)$ is that of $P$ at $(x+t,h)$, and that of $P\circ\phi$ at $(y,h)$ is that of
$P$ at $(\phi(y),(\phi(h_j))_j)$, since $\phi$ is additive; finite sums follow by induction, and the
last property from the case of homomorphisms applied to the evaluations $x\mapsto x_i$. For phases we
use $\Cj^k\ee{-t}=\ee{-\bigl((-1)^kt\bigr)}$ for $k\in\N$ and $t\in\T$, which follows by induction on
$k$ from $\overline{\ee u}=\ee{-u}$, and $\prod_{j\in S}\ee{-t_j}=\ee{-\sum_{j\in S}t_j}$ for every
finite set $S$.

On a product of factors of pairwise coprime torsion every polynomial splits along the factors. For
$i\in\nset n$ and $a\in A_i$ let $\iota_i(a)\in X$ be the element with coordinate $a$ at $i$ and $0$
elsewhere.

\begin{lemma}\label{lem:split}
Let $n,d\in\N$, let $A=(A_i)_{i\in\nset n}$ be a family of abelian groups and $\mf=(m_i)_{i\in\nset n}$
a pairwise coprime family of natural numbers with $m_iA_i=0$ for every $i$, and let $P\colon X\to\T$
be a polynomial of degree at most $d$. Then for every $x\in X$
\[
P(x)=P(0)+\sum_{i\in\nset n}\bigl(P(\iota_i(x_i))-P(0)\bigr).
\]
\end{lemma}

\begin{proof}
Let $G$ be an abelian group, $k\in G$ and $e\in\N$. Splitting $\cube{e+2}$ by the bit of index $0$ shows that
the alternating sum of \cref{def:polynomial} for $P$ at $(x,(k,h))$ is minus that for
$x\mapsto P(x+k)-P(x)$ at $(x,h)$; so if $P\colon G\to\T$ has degree at most $e+1$, then
$x\mapsto P(x+k)-P(x)$ has degree at most $e$. Next let $p\in\N$ with $pk=0$; we show
$p^e\bigl(P(x+k)-P(x)\bigr)=0$ for every $P$ of degree at most $e$ and every $x$, by induction on
$e$. For $e=0$ the alternating sum at $(x,(k))$ is $P(x)-P(x+k)$. For the step put
$Q(x)=P(x+k)-P(x)$; by the induction hypothesis for $Q$, $p^eQ(x+jk)=p^eQ(x)$ for every $j\in\N$, and
$\sum_{j<p}Q(x+jk)=P(x+pk)-P(x)=0$, so $p^{e+1}Q(x)=\sum_{j<p}p^eQ(x+jk)=0$. Now let $p,q\in\N$ be
coprime, $y,z\in G$ with $py=0$, $qz=0$, $P$ of degree at most $d$ and $w\in G$, and put
$E=P(w+y+z)-P(w+y)-P(w+z)+P(w)$. Then $E$ is the difference of the increments of $P$ by $y$ at $w+z$
and at $w$, so $p^dE=0$, and in the same way $q^dE=0$; since $p^d$ and $q^d$ are coprime, $E=0$.

For a finite set $S\subseteq\nset n$ put $x_S=\sum_{i\in S}\iota_i(x_i)$. We show
$P(x_S)=P(0)+\sum_{i\in S}(P(\iota_i(x_i))-P(0))$ by induction on $S$; for $S=\nset n$ this is the
lemma, since $x_{\nset n}=x$. For $S=\emptyset$ both sides are $P(0)$. If $j\notin S$, then
$m_j\iota_j(x_j)=0$, $\bigl(\prod_{i\in S}m_i\bigr)x_S=0$, and $m_j$ is coprime to $\prod_{i\in S}m_i$, so the
previous step with $w=0$ gives $P(x_S+\iota_j(x_j))=P(x_S)+P(\iota_j(x_j))-P(0)$, which with the
induction hypothesis is the claim for $S\cup\{j\}$.
\end{proof}

\begin{lemma}\label{lem:phase}
Let $s\in\N$ and let $c$ be a real number with $0<c\le1$. Let $n\in\N$, let $A=(A_i)_{i\in\nset n}$
be a family of finite abelian groups, and let $D=(D_i)_{i\in\nset n}$ be real numbers with $D_i\ge1$
for every $i$. Assume that for every $i\in\nset n$, every bounded $g\colon A_i\to\C$ and every real
number $\eta$ with $0<\eta\le\unorm gs$ there is a polynomial $P\colon A_i\to\T$ of degree at most
$s-1$ with
\[
c\eta^{D_i}\le\Bigl\lvert\E_{a\in A_i}g(a)\ee{-P(a)}\Bigr\rvert .
\]
Let $\Phi\colon X\to\C$ be bounded and satisfy the dual bound \eqref{eq:dual} of order $s$, let
$w_i\colon A_i\to\C$ be bounded for every $i\in\nset n$, and let $\epsilon>0$ be a real number with
\[
\epsilon\le\Bigl\lvert\E_{x\in X}\Phi(x)\prod_{i\in\nset n}w_i(x_i)\Bigr\rvert .
\]
Then there are polynomials $P_i\colon A_i\to\T$ of degree at most $s-1$, for $i\in\nset n$, with
\[
\bigl(c^n\epsilon\bigr)^{\prod_{i\in\nset n}2D_i}\le
\Bigl\lvert\E_{x\in X}\Phi(x)\prod_{i\in\nset n}\ee{-P_i(x_i)}\Bigr\rvert .
\]
\end{lemma}

\begin{proof}
The statement is proved by induction on $n$, for all families $A$, $D$, functions $\Phi$, $w$ and
numbers $\epsilon$ at once. For $n=0$ take the empty family of polynomials. Both products over $i$
are empty, $c^0=1$ and the exponent is $1$, so the conclusion is the hypothesis on $\epsilon$.

Let $n\in\N$, assume the statement for families of length $n$, and let $A$, $D$, $\Phi$, $w$ and
$\epsilon$ be as in the statement for a family of length $n+1$. Put $Y=\prod_{i\in\nset n}A_{i+1}$,
$\Phi_t=\Phi\circ\htail n^{-1}$ on $A_0\times Y$ with the head-tail isomorphism $\htail n$ of
\cref{sec:manyfactor}, and $W(y)=\prod_{i\in\nset n}w_{i+1}(y_i)$ for $y\in Y$, a bounded function.
As in the proof of \cref{lem:product-tests}, $\Phi_t$ is bounded and satisfies \eqref{eq:dual}, and
for bounded $u\colon A_0\to\C$ and $w'\colon Y\to\C$ the contractions
$a\mapsto\E_y\Phi_t(a,y)w'(y)$ on $A_0$ and $y\mapsto\E_au(a)\Phi_t(a,y)$ on $Y$ are bounded and
satisfy \eqref{eq:dual}: by Fubini their pairings with $v$ are the pairings of $\Phi_t$ with
$v\otimes w'$ and $u\otimes v$, and $\abs{\ga s{w'}},\abs{\ga su}\le1$ by \cref{lem:cube}(c), so
\eqref{eq:tensor} applies. Let $\Phi_0$ be the contraction against $W$. By Fubini and the transport
along $\htail n$, $\E_aw_0(a)\Phi_0(a)=\E_{x\in X}\Phi(x)\prod_{i\in\nset{n+1}}w_i(x_i)$, so
$\epsilon\le\abs{\E_aw_0(a)\Phi_0(a)}$ and $\epsilon^2\le\unorm{\Phi_0}s$ by
\cref{lem:pairing-norm}. The hypothesis on $A_0$, applied to $\Phi_0$ and $\eta=\epsilon^2>0$, gives
a polynomial $P_0\colon A_0\to\T$ of degree at most $s-1$ with
$c(\epsilon^2)^{D_0}\le\abs{\E_a\Phi_0(a)u_0(a)}$, where $u_0(a)=\ee{-P_0(a)}$ is bounded. Let
$\Phi'$ be the contraction against $u_0$. By Fubini,
$\E_a\Phi_0(a)u_0(a)=\E_{y\in Y}\Phi'(y)\prod_{i\in\nset n}w_{i+1}(y_i)$, whose modulus is therefore
at least $c(\epsilon^2)^{D_0}>0$. The induction hypothesis, applied to $(A_{i+1})_{i\in\nset n}$,
$(D_{i+1})_{i\in\nset n}$, the hypotheses on the factors $A_{i+1}$, $\Phi'$, the tests
$(w_{i+1})_{i\in\nset n}$ and this threshold, gives polynomials $P'_i\colon A_{i+1}\to\T$ of degree
at most $s-1$ with
\[
\bigl(c^n\cdot c(\epsilon^2)^{D_0}\bigr)^{B'}\le
\Bigl\lvert\E_{y\in Y}\Phi'(y)\prod_{i\in\nset n}\ee{-P'_i(y_i)}\Bigr\rvert,
\qquad B'=\prod_{i\in\nset n}2D_{i+1}.
\]
Put $P_{i+1}=P'_i$ for $i\in\nset n$. It remains to compare the two sides.

The number $B'$ is nonnegative, as a product of numbers $2D_{i+1}\ge2$. Since $0<c^{n+1}\le1$ and
$2D_0\ge1$, we have $(c^{n+1})^{2D_0}\le c^{n+1}$, and $\epsilon^{2D_0}=(\epsilon^2)^{D_0}$. Hence
$(c^{n+1}\epsilon)^{2D_0}\le c^{n+1}(\epsilon^2)^{D_0}=c^n\cdot c(\epsilon^2)^{D_0}$. Since
$\prod_{i\in\nset{n+1}}2D_i=2D_0B'$ and $t\mapsto t^{B'}$ is increasing on the nonnegative reals,
\[
\bigl(c^{n+1}\epsilon\bigr)^{\prod_{i\in\nset{n+1}}2D_i}
=\Bigl(\bigl(c^{n+1}\epsilon\bigr)^{2D_0}\Bigr)^{B'}\le
\bigl(c^n\cdot c(\epsilon^2)^{D_0}\bigr)^{B'}\le
\Bigl\lvert\E_{y\in Y}\Phi'(y)\prod_{i\in\nset n}\ee{-P'_i(y_i)}\Bigr\rvert .
\]
Finally, by the definition of $\Phi'$, Fubini and the transport along $\htail n$ applied with
$\varphi(a,y)=\ee{-P_0(a)}\prod_{i\in\nset n}\ee{-P'_i(y_i)}$, the last average equals
$\E_{x\in X}\Phi(x)\prod_{i\in\nset{n+1}}\ee{-P_i(x_i)}$, which is the conclusion for the family of
length $n+1$.
\end{proof}

\subsection{Accumulating the phase losses}\label{sec:inverse-losses}

\begin{proof}[Proof of \cref{thm:inverse}]
Let $n$, $s$, $(m_i)$, $A$, $c$, $D$, the hypothesis on the factors, $f$ and $\delta$ be as in
\cref{thm:inverse}, put $q=2^s$, $B=\prod_{i\in\nset n}2D_i\ge0$ and $\Mst=\Lst B\ge0$, and let
$\epsilon_0=\delta^q$, so that $0<\epsilon_0\le\abs{\ga sf}$ by \cref{lem:cube}(d). Two comparisons
of exponents are used. First, $n\le\Lst$, since
$n\le2^n=\prod_{i\in\nset n}2\le\prod_{i\in\nset n}2^{s+1}\km{m_i}^{s-2}$, as $\km{m_i}\ge1$. Second,
$\Lst\le L$ and hence $\Mst\le M$, since $\km{m_i}\le\Kx{m_i}$ for every $i$ (\cref{lem:exponents}).

Replacing the vertices by phases. For every $S\subseteq\cube s$ with $o\notin S$ there are
polynomials $P_{\omega,i}\colon A_i\to\T$ of degree at most $s-1$, $\omega\in\cube s$,
$i\in\nset n$, such that the family $F$ with $F_\omega(x)=\prod_{i\in\nset n}\ee{-P_{\omega,i}(x_i)}$
for $\omega\in S$ and $F_\omega=f$ for $\omega\notin S$ satisfies
\begin{equation}\label{eq:loss}
(c\epsilon_0)^{(\Mst+1)^{\card S}}\le c\,\abs{\gi sF}.\tag{P}
\end{equation}
The induction on $S$ follows the proof of \cref{thm:many-factor}. For $S=\varnothing$ take all
$P_{\omega,i}=0$; then $\gi sF=\ga sf$ and \eqref{eq:loss} reads $c\epsilon_0\le c\abs{\ga sf}$. Let
$S$ satisfy \eqref{eq:loss} with polynomials $P_{\omega,i}$ and family $F$, and let
$\nu\in\cube s\setminus S$ with $\nu\ne o$. Every member of $F$ is bounded. Put
$\epsilon=\abs{\gi sF}$; then $\epsilon\le1$ by \cref{lem:cube}(c), and
$c\epsilon\ge(c\epsilon_0)^{(\Mst+1)^{\card S}}>0$, so $\epsilon>0$. As in the proof of
\cref{thm:many-factor}, the dual function $\Phi=\dualf\nu F$ is bounded and satisfies
\eqref{eq:dual}, $\epsilon=\abs{\E_y\psi(y)\Phi(y)}$ for the bounded function
$\psi=\Cj^{\wt\nu}\circ F_\nu$, and \cref{lem:product-tests} gives bounded $u'_i\colon A_i\to\C$ with
$\epsilon^{\Lst}\le\abs{\E_x\Phi(x)\prod_iu'_i(x_i)}$. \Cref{lem:phase}, applied to $\Phi$, the tests
$u'_i$ and the threshold $\epsilon^{\Lst}>0$, gives polynomials $P'_i\colon A_i\to\T$ of degree at
most $s-1$ with
\[
\bigl(c^n\epsilon^{\Lst}\bigr)^B\le\Bigl\lvert\E_{x\in X}\Phi(x)\prod_{i\in\nset n}\ee{-P'_i(x_i)}\Bigr\rvert .
\]
Replace $P_{\nu,i}$ by $(-1)^{\wt\nu}P'_i$, a polynomial of degree at most $s-1$ by the closure
properties. By $\Cj^k\ee{-t}=\ee{-((-1)^kt)}$ and since $\Cj^k$ commutes with products, the new member
at $\nu$ is $\Cj^{\wt\nu}$ of $x\mapsto\prod_i\ee{-P'_i(x_i)}$, so, as in the proof of
\cref{thm:many-factor}, the new family $F'$ has
$\gi s{F'}=\E_y\Phi(y)\prod_i\ee{-P'_i(y_i)}$. Since $n\le\Lst$ and $0<c\le1$,
$(c\epsilon)^{\Lst}=c^{\Lst}\epsilon^{\Lst}\le c^n\epsilon^{\Lst}$; raising to the power $B\ge0$ gives
$(c\epsilon)^{\Mst}\le\abs{\gi s{F'}}$. Moreover $c\epsilon\le c$. Hence
\[
(c\epsilon_0)^{(\Mst+1)^{\card S+1}}=\Bigl((c\epsilon_0)^{(\Mst+1)^{\card S}}\Bigr)^{\Mst+1}
\le(c\epsilon)^{\Mst+1}=(c\epsilon)^{\Mst}\cdot c\epsilon\le c\,\abs{\gi s{F'}},
\]
the first inequality being \eqref{eq:loss} for $S$ raised to the power $\Mst+1\ge0$. This is
\eqref{eq:loss} for $S\cup\{\nu\}$; the factor $c$ on its right-hand side is what makes the induction
close.

Collapsing the phases. Take $S=\cube s\setminus\{o\}$, so that $\card S=q-1$, and, as in the proof of
\cref{thm:many-factor}, fix $h\in X^s$ with $\abs{\gi sF}\le\abs{\E_{x\in X}\cp Fxh}$. For
$i\in\nset n$ and $a\in A_i$ put
\[
Q_i(a)=\sum_{\omega\in S}(-1)^{\wt\omega}P_{\omega,i}\bigl(a+\cs\omega h_i\bigr).
\]
In $\cp Fxh$ the factor at $o$ is $f(x)$, and by the two identities for phases the product of the
other factors is $\ee{-\sum_iQ_i(x_i)}$; so $\cp Fxh=f(x)\,\ee{-\sum_iQ_i(x_i)}$ for every $x\in X$.
By the closure properties every $Q_i$ is a polynomial of degree at most $s-1$, and so is
$x\mapsto\sum_iQ_i(x_i)$ on $X$. Therefore
\[
(c\delta^q)^{(\Mst+1)^{q-1}}\le c\,\abs{\gi sF}\le
c\,\Bigl\lvert\E_{x\in X}f(x)\,\ee{-\textstyle\sum_{i\in\nset n}Q_i(x_i)}\Bigr\rvert .
\]
Since $0<c\delta^q\le1$ and $\Mst\le M$, the left-hand side is at least
$(c\delta^q)^{(M+1)^{q-1}}$, and since $c\le1$ the factor $c$ on the right may be dropped; this is the
bound with $M$. If instead the factor $A_i$ satisfies the hypothesis with its own prefactor $c_i>0$,
then $c=\min(\{1\}\cup\{c_i\})$ satisfies $0<c\le1$ and $c\eta^{D_i}\le c_i\eta^{D_i}$, so the
hypothesis holds with the common prefactor $c$.
\end{proof}

Applied to the primary components of a group of squarefree exponent, \cref{thm:inverse} gives the
following transfer.

\begin{corollary}\label{cor:squarefree}
Let $s\ge2$ and let $a$ be a squarefree positive integer. Assume that for every prime $p$ dividing
$a$ there are real numbers $c$ and $D$ with $0<c\le1$ and $D\ge1$ such that for every $r\in\N$,
every bounded $g\colon(\Zm p)^r\to\C$ and every real number $\eta$ with $0<\eta\le\unorm gs$ there
is a polynomial $P\colon(\Zm p)^r\to\T$ of degree at most $s-1$ with
$c\eta^D\le\abs{\E_xg(x)\ee{-P(x)}}$. Then there are real numbers $b>0$ and $C\ge1$ such that for
every finite abelian group $G$ with $aG=0$, every bounded $f\colon G\to\C$ and every real number
$\delta$ with $0<\delta\le\unorm fs$ there is a polynomial $P\colon G\to\T$ of degree at most
$s-1$ with
\[
b\,\delta^C\le\Bigl\lvert\E_{x\in G}f(x)\ee{-P(x)}\Bigr\rvert .
\]
\end{corollary}

\begin{proof}
Let $p_0,\dots,p_{n-1}$ be the distinct prime divisors of $a$; they are pairwise coprime and
$\prod_ip_i=a$. Fix $c_i$ and $D_i$ as in the hypothesis for $p=p_i$. The hypothesis for $p_i$ holds
on every finite abelian group $V$ with $p_iV=0$: such a group is a vector space over $\Zm{p_i}$ of
some finite dimension $r$, so there is an isomorphism $\theta\colon V\to(\Zm{p_i})^r$, and for bounded $g$
on $V$ a polynomial $P$ for $g\circ\theta^{-1}$ gives the polynomial $P\circ\theta$ on $V$, with the same
norm and the same average by \eqref{eq:iso}. Let $G$ be a finite abelian group with $aG=0$ and
$G_i=\{x\in G:p_ix=0\}$. By the Chinese remainder theorem there are integers $e_i$ with
$e_i\equiv1\pmod{p_i}$ and $p_j\mid e_i$ for $j\ne i$; then $e_ix\in G_i$ for $x\in G$, as
$a\mid p_ie_i$, $x=\sum_ie_ix$, as $\sum_ie_i\equiv1\pmod a$, and $e_i$ acts on $G_j$ as the identity
for $j=i$ and as zero for $j\ne i$, so $(x_i)\mapsto\sum_ix_i$ is an isomorphism
$\prod_iG_i\to G$. \Cref{thm:inverse}, applied to $(G_i)$, the annihilators $p_i$, the prefactor
$c=\min(\{1\}\cup\{c_i\})$, the exponents $D_i$ and $f$ transported to $\prod_iG_i$, gives polynomials
$Q_i$ such that $x\mapsto\sum_iQ_i(x_i)$ has degree at most $s-1$ and
$(c\delta^q)^T\le\abs{\E_xf(x)\ee{-\sum_iQ_i(x_i)}}$, where $T=(M+1)^{q-1}$ with $L$ and $M$ for the
families $(p_i)$ and $(D_i)$. Put $b=c^T>0$ and $C=qT$, which is at least $1$ as $M\ge0$; then
$(c\delta^q)^T=b\delta^C$, and transporting back to $G$ gives $P$.
\end{proof}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item Is there, for every $s\ge4$, a real number $C_s$ such that the conclusion of
\cref{thm:two-factor} holds with the exponent $C_s\log_2(2m)$ in place of $q\km m^{s-2}$, for all
$m\ge1$ and all groups $A$ and $B$ satisfying its hypotheses? For $s\ge4$, what is the order of
growth, as $m\to\infty$, of the infimum of the real numbers $C$ such that the conclusion holds with
$\delta^C$ in place of $\delta^{q\km m^{s-2}}$ for all such groups?
\item What is the supremum of $\abs{\E_{(a,b)}f(a,b)u(a)v(b)}$ over all bounded functions $u$ and
$v$, for the function $f$ of \cref{thm:consecutive}?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the Lean declarations of a numbered statement and the files that contain them. The five main formal results are \texttt{R0118} and
\texttt{R0119} of batch \texttt{B0056} (\cref{thm:two-factor,thm:many-factor}) and \texttt{R0147},
\texttt{R0148} and \texttt{R0146} of batch \texttt{B0069} (\cref{thm:consecutive,thm:inverse}) of
\cite{clarelab2026math}; the other declarations belong to these batches or to the Lake projects
\texttt{papers/P0026/lean} and \texttt{papers/P0026/lean-inverse} of \cite{li2026math}, which
build on batch \texttt{B0056} and on batch \texttt{B0069} respectively.

A path such as \texttt{B0056/Gowers/Cube.lean} denotes the file
\path{batches/B0056/B0056/Gowers/Cube.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0056}, and the names in it are relative to the namespace \texttt{B0056}. A path such as
\texttt{B0069/Statements/Main.lean} denotes the file \path{batches/B0069/B0069/Statements/Main.lean}
of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}, the commit of the
tag \texttt{B0069}, and the names in it are relative to the namespace \texttt{B0069}. A path such as
\texttt{P0026/Theorems.lean} denotes the file \path{papers/P0026/lean/P0026/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0026}. A path such as
\texttt{P0026Inverse/Theorems.lean} denotes the file
\path{papers/P0026/lean-inverse/P0026Inverse/Theorems.lean} of \cite{li2026math}, and the names in
it are relative to the namespace \texttt{P0026Inverse}. A path such as
\texttt{Mathlib/Algebra/Group/AddChar.lean} denotes that file of Mathlib at commit
\texttt{fc4f59e5}, the commit on which both Lake projects build, and the names in it are given with
their namespaces.

Batch \texttt{B0069} contains, in the directory \texttt{batches/B0069/B0056}, copies of the fifteen
files of batch \texttt{B0056} that its files import directly or indirectly. Thirteen of them are
identical with the files of the same names in batch \texttt{B0056}; in the copies of
\path{Statements/Main.lean} and \path{ManyFactors.lean} the declarations that batch \texttt{B0069}
does not use are removed, and the remaining declarations, among them \path{gowersNorm},
\path{piFinSuccAddEquiv} and \path{exists_product_correlation}, have the same statements as in batch
\texttt{B0056}. The declarations of batch \texttt{B0056} that the proofs of batch \texttt{B0069} and of \texttt{papers/P0026/lean-inverse} use
are listed with the paths of batch \texttt{B0056}, and the copies are not listed separately.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:two-factor}] \path{Statements.TwoFactorCutNorm}, \path{R0118}, \path{two_factor_cut_norm}, \path{thm_two_factor}, \path{cor_two_factor_inner}, \path{innerBound}, \path{innerTwoFactorExponent}, \path{factorBound}, \path{innerBound_le_factorBound}, \path{innerTwoFactorExponent_le}, \path{largeFiberExponent}, in \path{B0056/Statements/Main.lean}, \path{B0056/Verify.lean}, \path{B0056/Main.lean}, \path{P0026/Theorems.lean}, \path{P0026/Cut.lean}, \path{P0026/Defs.lean}, \path{B0056/LargeFiber.lean}
\item[\cref{thm:consecutive}] \path{Statements.ZModProductPhase}, \path{Statements.CutNormExponentLowerBound}, \path{R0147}, \path{R0148}, \path{zmod_product_phase}, \path{cut_norm_exponent_lower_bound}, \path{thm_phase}, \path{thm_exponent}, \path{exp_eq_stdAddChar}, \path{norm_stdAddChar}, \path{sum_val_eq_sum_range}, \path{norm_expect_stdAddChar_mul_le}, \path{sum_weight_sq}, \path{cor_cut_sharp}, \path{cut_sharp_le}, \path{exponent_ge_logb_sqrt}, in \path{B0069/Statements/Main.lean}, \path{B0069/Verify.lean}, \path{B0069/Main.lean}, \path{P0026Inverse/Theorems.lean}, \path{B0069/ZModProduct/CutNorm.lean}, \path{P0026Inverse/CutBound.lean}, \path{P0026Inverse/Exponent.lean}
\item[\cref{thm:many-factor}] \path{Statements.CoprimeFactorCutNorm}, \path{R0119}, \path{coprime_factor_cut_norm}, \path{thm_coprime_factor}, \path{exists_pow_le_norm_gowersInner_prod}, \path{cor_coprime_factor_inner}, \path{innerBound}, \path{innerProductExponent}, \path{productExponent}, \path{innerProductExponent_le}, \path{largeFiberExponent}, in \path{B0056/Statements/Main.lean}, \path{B0056/Verify.lean}, \path{B0056/Main.lean}, \path{P0026/Theorems.lean}, \path{B0056/ManyFactors.lean}, \path{P0026/Cut.lean}, \path{P0026/Defs.lean}, \path{B0056/LargeFiber.lean}
\item[\cref{thm:inverse}] \path{IsPolynomialOfDegreeAtMost}, \path{Statements.CoprimeFactorInverseTheorem}, \path{R0146}, \path{coprime_factor_inverse_theorem}, \path{thm_inverse}, \path{le_prod_two_pow_mul_pow}, \path{exists_pow_le_norm_gowersInner_phase}, \path{cubeProduct_phase}, \path{exists_phase_internal}, \path{cor_inverse_internal}, \path{cor_inverse_mul}, \path{cor_inverse_varying}, \path{largeFiberExponent}, in \path{B0069/Statements/Main.lean}, \path{B0069/Verify.lean}, \path{B0069/Main.lean}, \path{P0026Inverse/Theorems.lean}, \path{B0069/InverseTheorem.lean}, \path{P0026Inverse/Constants.lean}, \path{B0056/LargeFiber.lean}
\item[\cref{def:exponents}] \path{largeFiberExponent}, \path{innerBound}, \path{innerProductExponent}, \path{factorBound}, in \path{B0056/LargeFiber.lean}, \path{P0026/Defs.lean}
\item[\cref{lem:exponents}] \path{forty_mul_largeFiberExponent_add_five_le}, \path{innerBound_le_factorBound}, in \path{B0056/LargeFiber.lean}, \path{P0026/Defs.lean}
\item[\cref{def:cube}] \path{conjPow}, \path{cubeSum}, \path{cubeProduct}, \path{gowersInner}, \path{gowersAvg}, \path{cubeProduct_fin_zero}, in \path{B0056/Gowers/Cube.lean}
\item[\cref{def:norm}] \path{gowersNorm}, \path{gowersNorm_eq}, \path{gowersAvg_zero}, in \path{B0056/Statements/Main.lean}, \path{B0056/Gowers/Cube.lean}
\item[\cref{def:deriv}] \path{mulDeriv}, in \path{B0056/Gowers/Cube.lean}
\item[\cref{def:polynomial}] \path{IsPolynomialOfDegreeAtMost}, in \path{B0069/Statements/Main.lean}
\item[\cref{lem:cube}] \path{gowersInner_succ}, \path{gowersInner_succ_eq_expect}, \path{gowersAvg_succ}, \path{gowersAvg_mulDeriv}, \path{mulDeriv_comm}, \path{norm_mulDeriv_le_one}, \path{gowersAvg_zero}, \path{gowersAvg_succ_eq}, \path{gowersAvg_one}, \path{re_gowersAvg_nonneg}, \path{norm_gowersAvg}, \path{norm_cubeProduct_le_one}, \path{norm_gowersInner_le_one}, \path{norm_gowersAvg_le_one}, \path{pow_le_norm_gowersAvg}, \path{le_gowersNorm_of_pow_le}, \path{norm_gowersAvg_sq_le_succ}, \path{le_gowersNorm_of_pow_le_of_le}, in \path{B0056/Gowers/Cube.lean}, \path{B0069/GowersNorm.lean}
\item[\cref{lem:free-vertex}] \path{norm_gowersInner_sq_le}, \path{expect_norm_sq_eq_expect_gowersInner}, \path{exists_eq_cons_forall_norm_le_one}, \path{norm_gowersInner_pow_le}, in \path{B0056/Gowers/CauchySchwarz.lean}
\item[\cref{def:dual}] \path{dualFunction}, in \path{B0056/Gowers/Dual.lean}
\item[\cref{lem:dual}] \path{gowersInner_eq_dualFunction}, \path{dualFunction_update}, \path{norm_dualFunction_le}, \path{norm_expect_mul_dualFunction_le}, in \path{B0056/Gowers/Dual.lean}
\item[\cref{prop:bsg}] \path{additiveEnergy}, \path{diffCount}, \path{additiveEnergy_eq}, \path{sum_diffCount}, \path{diffCount_le}, \path{card_filter_sub_mem}, \path{exists_popular_differences}, \path{neighborhood}, \path{codegree}, \path{codegree_comm}, \path{sum_card_neighborhood}, \path{card_neighborhood_pairs}, \path{sum_card_bad_pairs_le}, \path{exists_dense_neighborhood}, \path{card_filter_product_eq_sum}, \path{card_le_card_add_card_filter_add_card_filter}, \path{alternatingSum}, \path{card_paths_le}, \path{exists_subset_card_sub_le}, \path{balog_szemeredi_gowers}, in \path{B0056/BalogSzemerediGowers.lean}
\item[\cref{lem:cover}] \path{exists_nsmul_cover}, in \path{B0056/LargeFiber.lean}
\item[\cref{prop:fibre}] \path{graphEnergy}, \path{mem_image_graph}, \path{additiveEnergy_image_graph}, \path{exists_large_fiber}, in \path{B0056/LargeFiber.lean}
\item[\cref{lem:box}] \path{boxCoeff}, \path{boxAvg}, \path{boxMeanSq}, \path{verticalDerivative}, \path{boxCoeff_eq}, \path{boxAvg_eq}, \path{boxAvg_eq_ofReal}, \path{boxAvg_eq_re}, \path{re_boxAvg_nonneg}, \path{exists_cut_ge_boxAvg}, \path{horizontalDerivative}, \path{fourierWeight}, \path{fourierWeight_nonneg}, \path{boxCoeff_eq_sum}, \path{expect_norm_boxCoeff_sq}, \path{fourierWeight_eq}, \path{expect_fourierWeight}, \path{norm_horizontalDerivative_le}, \path{sum_fourierWeight_le}, \path{sum_fourierCoeff_verticalDerivative_le}, \path{sum_fourierWeight_eq}, in \path{B0056/Box/Basic.lean}, \path{B0056/Box/Fourier.lean}, \path{B0056/Box/Energy.lean}
\item[\cref{lem:fourth-moment}] \path{addChar_four_mul}, \path{addChar_apply_four_mul}, \path{expect_sum_norm_pow_four}, \path{sum_fourierWeight_eq}, in \path{B0056/Box/Energy.lean}
\item[\cref{lem:concentration}] \path{addChar_eq_zero_of_nsmul_eq_zero}, \path{sq_sum_mul_le}, \path{sum_mul_pow_four_le}, \path{half_pow_mul_boxMeanSq_pow_le_re_boxAvg}, in \path{B0056/Box/Energy.lean}
\item[\cref{prop:descent}] \path{re_expect_mul_conj_le}, \path{re_gowersAvg_succ_le}, \path{boxDerivGowersAvg}, \path{boxDerivGowersAvg_zero}, \path{boxDerivGowersAvg_one}, \path{boxDerivGowersAvg_succ}, \path{boxDerivGowersAvg_eq_re}, \path{re_gowersAvg_le_re_boxDerivGowersAvg}, \path{re_boxDerivGowersAvg_succ_pow_le}, \path{re_boxDerivGowersAvg_pow_le}, in \path{B0056/TwoFactor.lean}
\item[\cref{lem:cut}] \path{exists_cut_of_gowersAvg}, in \path{B0056/TwoFactor.lean}
\item[\cref{cor:four-cycle}] \path{cor_four_cycle}, \path{twoFactorExponent}, \path{innerBound}, \path{innerBound_le_factorBound}, in \path{P0026/Cut.lean}, \path{P0026/Defs.lean}
\item[\cref{lem:columns}] \path{sum_norm_expect_mul_stdAddChar_sq}, in \path{B0069/ZModProduct/CutNorm.lean}
\item[\cref{lem:third-norm}] \path{expect_comp_snd}, \path{cubeProduct_fin_two}, \path{cubeProduct_eq_stdAddChar}, \path{le_card_filter_val}, \path{card_filter_val_add_lt}, \path{card_filter_eight_mul_val_lt}, \path{half_le_norm_expect_cubeProduct}, \path{pow_le_norm_gowersAvg_three}, \path{half_le_gowersNorm}, in \path{B0069/ZModProduct/GowersNorm.lean}
\item[\cref{lem:pairing-norm}] \path{sq_le_gowersNorm_of_le_norm_expect_mul}, in \path{B0069/PhaseCorrelation.lean}
\item[\cref{lem:product-tests}] \path{exists_product_correlation}, \path{piFinSuccAddEquiv}, \path{piFinSuccAddEquiv_symm_apply}, \path{eq_zero_of_nsmul_eq_zero_of_coprime}, in \path{B0056/ManyFactors.lean}
\item[\cref{lem:split}] \path{sum_cube_succ}, \path{sum_ite_cons}, \path{sum_sign_cons}, \path{isPolynomial_sub_shift}, \path{nsmul_pow_shift_eq_zero}, \path{cross_eq}, \path{cor_split}, \path{eq_zero_of_nsmul_eq_zero_of_coprime}, in \path{P0026Inverse/Split.lean}, \path{B0056/ManyFactors.lean}
\item[\cref{lem:phase}] \path{exists_polynomial_phase_correlation}, \path{piFinSuccAddEquiv_apply}, in \path{B0069/PhaseCorrelation.lean}
\item[\cref{cor:squarefree}] \path{torsionSub}, \path{inverse_of_addEquiv}, \path{exists_addEquiv_fin_zmod}, \path{exists_addEquiv_pi_torsionSub}, \path{exists_primeFactors_fin}, \path{cor_squarefree}, in \path{P0026Inverse/Squarefree.lean}
\end{itemize}
\end{small}

The following rows list in the same way the declarations of results stated in the text outside the
numbered statements.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{sec:conventions}] \path{conj_expect}, \path{expect_prod_type}, \path{expect_fin_cons}, \path{expect_add_right}, \path{expect_sub_right}, \path{expect_comm_three}, \path{exists_norm_expect_le}, \path{pow_expect_le_expect_pow}, \path{sq_expect_le_expect_sq}, \path{norm_expect_sq_le}, \path{norm_expect_le_one}, \path{expect_norm_sq_le_one}, \path{norm_mul_le_one}, \path{norm_mul_conj_le_one}, \path{norm_prod_le_one}, \path{Finset.expect_comm}, in \path{B0056/Average.lean}, \path{Mathlib/Algebra/BigOperators/Expect.lean}
\item[before \cref{lem:cube}] \path{conjPow_zero}, \path{conjPow_succ}, \path{conjPow_conj}, \path{conjPow_mul}, \path{conjPow_prod}, \path{norm_conjPow}, \path{conjPow_conjPow}, \path{card_cons_filter}, \path{cubeSum_cons}, \path{prod_cube_succ}, \path{cubeProduct_cons}, \path{cubeProduct_mul_conj}, \path{gowersAvg_conj}, \path{norm_gowersAvg_conjPow}, in \path{B0056/Gowers/Cube.lean}
\item[after \cref{thm:consecutive}] \path{nsmul_zmod_self}, \path{injective_nsmul_zmod_succ}, \path{TwoFactorAdmissible}, \path{cor_admissible}, \path{natLog_le_logb}, \path{one_le_logb}, \path{twoFactorExponent}, \path{factorBound}, \path{innerTwoFactorExponent}, \path{innerBound}, \path{cor_threshold_le_one}, \path{cor_admissible_log}, \path{innerTwoFactorExponent_three_le}, \path{cor_admissible_three_inner}, \path{IsAdmissibleExponent}, \path{cor_admissible_ge}, \path{cor_admissible_ge_sqrt}, \path{logb_three_halves_le}, \path{cor_admissible_ge_three_halves}, in \path{P0026Inverse/Exponent.lean}, \path{P0026/Admissible.lean}, \path{P0026/Defs.lean}, \path{P0026/Degenerate.lean}, \path{P0026/Corollaries.lean}
\item[\cref{sec:intro}] \path{cor_two_factor_at_norm}, \path{cor_coprime_factor_at_norm}, \path{twoFactorExponent}, \path{twoFactorExponent_pos}, \path{productExponent}, \path{productExponent_pos}, in \path{P0026/Cut.lean}, \path{P0026/Defs.lean}
\item[after \cref{lem:free-vertex}] \path{cubeProduct_comp_perm}, \path{gowersInner_comp_perm}, \path{norm_gowersInner_update_zero}, \path{norm_gowersInner_sq_le_mul}, \path{norm_gowersInner_sq_le_update}, \path{fixCoords}, \path{fixCoords_empty}, \path{fixCoords_univ}, \path{fixCoords_update}, \path{prod_update_mul_eq_sq}, \path{prod_norm_gowersInner_fix_le}, \path{norm_gowersInner_pow_le_prod}, in \path{P0026/FreeVertices.lean}
\item[\eqref{eq:iso}, \eqref{eq:tensor}] \path{gowersAvg_comp_addEquiv}, \path{expect_comp_addEquiv}, \path{cubeSum_fst}, \path{cubeSum_snd}, \path{gowersAvg_tensor}, in \path{B0056/Gowers/Product.lean}
\item[\eqref{eq:inversion}--\eqref{eq:shift}] \path{fourierCoeff}, \path{conj_mul_addChar}, \path{sum_conj_mul_addChar}, \path{expect_mul_conj_addChar}, \path{fourier_inversion}, \path{sum_fourierCoeff_mul_conj}, \path{sum_norm_fourierCoeff_sq}, \path{expect_mul_conj_shift}, \path{expect_norm_sum_sq}, \path{addChar_map_sum}, in \path{B0056/Fourier.lean}, \path{P0026/OrderTwo.lean}
\item[\eqref{eq:order-two}] \path{re_gowersAvg_two}, \path{cor_order_two}, in \path{P0026/OrderTwo.lean}
\item[\eqref{eq:tensor-power}] \path{tensorPower}, \path{le_of_forall_mul_pow_le}, \path{expect_prod_pi}, \path{mulDeriv_prod}, \path{boxCoeff_tensorPower}, \path{boxAvg_tensorPower}, \path{boxMeanSq_tensorPower}, \path{boxMeanSq_pow_le_re_boxAvg}, in \path{B0056/Box/TensorPower.lean}
\item[\cref{sec:obstruction}] \path{ZMod.stdAddChar}, \path{ZMod.stdAddChar_apply}, \path{ZMod.toCircle_apply}, \path{ZMod.toCircle_natCast}, \path{ZMod.isPrimitive_stdAddChar}, \path{AddChar.map_zero_eq_one}, \path{AddChar.map_add_eq_mul}, \path{AddChar.map_neg_eq_conj}, \path{AddChar.sum_mulShift}, in \path{Mathlib/Analysis/SpecialFunctions/Complex/CircleAddChar.lean}, \path{Mathlib/Algebra/Group/AddChar.lean}, \path{Mathlib/Analysis/RCLike/Basic.lean}, \path{Mathlib/NumberTheory/LegendreSymbol/AddCharacter.lean}
\item[before \cref{lem:split}] \path{IsPolynomialOfDegreeAtMost.zero}, \path{IsPolynomialOfDegreeAtMost.add}, \path{IsPolynomialOfDegreeAtMost.zsmul}, \path{IsPolynomialOfDegreeAtMost.comp_add_right}, \path{IsPolynomialOfDegreeAtMost.sum}, \path{IsPolynomialOfDegreeAtMost.comp_addMonoidHom}, \path{isPolynomialOfDegreeAtMost_sum_apply}, \path{conjPow_toCircle_neg}, \path{prod_toCircle_neg}, in \path{B0069/NonclassicalPolynomial.lean}
\end{itemize}
\end{small}

\end{document}